\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,top=23mm,bottom=22mm,left=25mm,right=25mm]{geometry}
\usepackage{amsmath,amssymb,booktabs}
\usepackage[unicode,hidelinks,pdfborder={0 0 0},allbordercolors={0 0 0}]{hyperref}
\hypersetup{pdfauthor={Sławomir Dubiel},pdftitle={Colour balance in dominating queen placements on boards of odd order}}
\newcommand{\smalltitle}[2]{\par\addvspace{8pt}\pdfbookmark[1]{#1. #2}{sec#1}{\large\bfseries #1.\quad #2\par}\nobreak}
\newcommand{\sectiontitle}[2]{\pdfbookmark[0]{#1. #2}{sec#1}\section*{#1.\enspace #2}}
\newcommand{\tbl}[1]{\refstepcounter{table}\par{\centering\small\textbf{\tablename~\thetable.}~#1\par}\vspace{2pt}}
\renewcommand{\tablename}{Table}

\newcommand{\lead}[2]{\subsection*{\pdfbookmark[1]{#2}{x#1}#2}}
\newcommand{\maj}[3]{\clearpage\phantomsection\label{#1}\pdfbookmark[0]{#2}{#1proof}\setcounter{section}{0}\renewcommand{\theHsection}{#1.\arabic{section}}\renewcommand{\thesection}{#1.\arabic{section}}\section*{#1.\quad #3}}
\newcommand{\examples}[4]{\par\medskip\noindent\begin{minipage}{\linewidth}\small\centering\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clc@{}}\toprule
#1&#2&#3\\\midrule
9&$(1,0),(8,1),(4,4),(0,7),(7,8)$&$1+4$\\
13&$(0,1),(1,0),(3,5),(5,11),(7,7),(9,3),(11,9)$&$2+5$\\\bottomrule
\end{tabular*}\par\smallskip\textbf{\tablename~A.} #4\end{minipage}\par\medskip}
\newcommand{\roadmap}[5]{\par\medskip\noindent\begin{minipage}{\linewidth}\small\centering\renewcommand{\arraystretch}{1.2}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clcc@{}}\toprule
#1&#2&#3&#4\\\midrule
I&$8h+7,\ h\ge1$&$(2h+2)+(2h+2)$&\pageref{I}\\
II&$4m+1,\ m\ge3$&$m+(m+1)$&\pageref{II}\\
III&$8h+3,\ h\ge2$&$(2h+1)+(2h+1)$&\pageref{III}\\\bottomrule
\end{tabular*}\par\smallskip\textbf{\tablename~B.} #5\end{minipage}\par\medskip}
\newcommand{\results}[5]{\par\medskip\noindent\begin{minipage}{\linewidth}\small\centering\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{}}\toprule
$h$&$n$&#1&#2&#3&#4\\\midrule
2&19&438&1\,011&1\,243&0\\
3&27&1\,347&2\,148&2\,738&0\\
4&35&3\,222&3\,874&5\,167&0\\
5&43&6\,219&5\,700&7\,916&0\\
6&51&11\,595&8\,713&12\,484&0\\
7&59&19\,778&12\,571&18\,501&0\\
8&67&30\,531&16\,285&24\,566&0\\
9&75&46\,883&21\,926&33\,738&0\\\midrule
\multicolumn{2}{l}{$\sum$}&120\,013&72\,228&106\,353&0\\\bottomrule
\end{tabular*}\par\smallskip\tbl{#5}\end{minipage}\par\medskip}

\title{Colour balance in dominating queen placements\\on boards of odd order}
\author{Sławomir Dubiel\\Independent researcher\\\href{mailto:slawomir.dubiel@gmail.com}{\mdseries\upshape slawomir.dubiel@gmail.com}}
\date{15 December 2026\quad{\small\href{https://doi.org/10.5281/zenodo.25230025}{doi:10.5281/zenodo.25230025}}}
\begin{document}
\maketitle\thispagestyle{plain}

\setlength{\abovedisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\belowdisplayskip}{5pt plus 1pt minus 2pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\begin{abstract}
I study queen placements in which every square is occupied or attacked and queens may attack one another. For every odd $n\ge11$ and exactly $(n+1)/2$ queens on distinct squares of the $n\times n$ board, I show that the two colour counts differ by at most one if and only if the placement is nonorthodox. In an orthodox placement the smaller colour class contains at most one queen, with a single exception at order 13. The threshold 11 is sharp. The proof combines polynomial interpolation, symmetries of two grids and second-moment estimates with finite computations. The accompanying programs reproduce the finite checks.
\end{abstract}

\lead{result}{Theorem and scope}
Let $Q_n$ be the queen's graph on the $n\times n$ board. We index columns $x$ and rows $y$ from 0 to $n-1$. The colour of a square is the parity of $x+y$. A placement dominates the board if every square is occupied or shares a row, column or diagonal with a queen. A placement is \emph{orthodox} if it occupies all rows of one parity and all columns of one, possibly different, parity.

\textbf{Theorem.} Let $n\ge11$ be odd. Fix a dominating placement of exactly $k=(n+1)/2$ queens on distinct squares. If the two colour classes contain $z$ and $k-z$ queens, put $s=\min\{z,k-z\}$. Then
\[
  \text{the placement is nonorthodox}\quad\Longleftrightarrow\quad
  s=\left\lfloor\frac{k}{2}\right\rfloor .
\]
An orthodox placement has $s\le1$ unless $n=13$ and $s=2$. All placements of this exceptional type form one orbit under the symmetries of the square.

The theorem gives necessary conditions for placements of the specified size. Existence at any given order is a separate question.

\lead{literature}{Relation to earlier results}
For $n=4m-1$, Davies \cite[Theorem~2.3]{odd} proved that $s\in\{m-1,m\}$ in the nonorthodox case and obtained equality $s=m$ under additional assumptions. Further restrictions appear in \cite[Corollary~3.3]{cert}. I exclude $s=m-1$ for every $4m-1\ge11$. The case $4m+1$ requires a separate argument because $k$ is then odd.

I use Lemmas 6 and 10 and Appendices C and M of Davies \cite{grid}. When both long classes are shortened and $g\ge6$ is even, his Lemma M.2 gives the first reflection. In Part III I obtain the second reflection by comparing two systems of equations. Failure of this reflection would force a fixed positive integer to be divisible by arbitrarily high powers of two.

The asymptotic bounds of Kong \cite{kong} and Korsky \cite{korsky} put the explicit threshold in context. For sufficiently large $n$, Korsky's bound $\gamma(Q_n)\ge(1/2+c)n$ for some $c>0$ already excludes domination by $k$ queens. The criterion here also applies to small and intermediate orders.

\lead{orthodox}{Orthodox placements}
Each axis has $k$ even and $k-1$ odd indices. Fix a compulsory parity on each axis. At most one queen per axis may lie outside its compulsory class. To have $s=2$, both compulsory classes must be odd and the two exceptions must be distinct queens. All other cases give $s\le1$.

Write the exceptions as $(a,d),(c,b)$, with $a,b$ even and $c,d$ odd. Each odd line contains one queen. The remaining $k-2$ queens occupy intersections of odd lines. The product of the empty columns and empty rows is a $(k-1)\times(k-1)$ grid of even squares. Only the diagonals of these $k-2$ queens can cover it.

If the diagonals of $r$ queens cover a grid of size $u\times v$, Lemma 6 of Davies \cite{grid} gives
\[
   \lceil u/2\rceil+\lceil v/2\rceil\le r+1 .
\]
At equality the mean of each coordinate set of even cardinality is the mean of the corresponding queen coordinates. For even $k$ the bound would give $k\le k-1$. Thus $n=4m+1$ and $k=2m+1$. Both axes have $2m$ elements and equality holds. Comparing the column means gives
\[
  2m+1-\frac{a}{2m}=\frac{4m^2-c}{2m-1},
  \qquad 2m(c-1)=(2m-1)a .
\]
Hence $2m\mid a$. Of the possibilities $0,2m,4m$, the middle one would give $c=2m$, contrary to its parity. After independent reflections of the axes we can therefore take $a=b=0$ and $c=d=1$.

Delete the first two rows and the first two columns. Every remaining odd line retains its queen. The intersections of empty lines were covered by diagonals of queens still on the board. We obtain a dominating placement of $(N-1)/2$ queens on a board of order $N=4m-1$. By the results of Weakley and of Finozhenok and Weakley \cite{weak,fw}, this is possible only for $N=3,11$. In our range this leaves $N=11$, so $n=13$.

\lead{smallorders}{Sharpness and uniqueness of the exception}
In the catalogue of Bozóki et al. \cite{catalogue}, solutions 7, 14, 15, 19 and 21 on $Q_9$ are nonorthodox with split $1+4$. Their orbits contain $2,4,2,2,2$ placements, respectively. On $Q_{13}$ solution 29 is orthodox with split $2+5$. Table A gives one example of each phenomenon.

\examples{Order}{Coordinates $(x,y)$}{Split}{Dominating placements at the boundary of the theorem.}

For $Q_{13}$ and each pair of even indices $a,b$, enumerate all bijections from the odd columns together with $a$ to the odd rows together with $b$, excluding $a\mapsto b$. This counts every placement with two exceptions exactly once. Of $k^2(k-1)(k-1)!=211\,680$ candidates, eight dominate the board. They are precisely the images of the second placement in Table A under the symmetries of the square.

For $Q_{11}$ with six queens we enumerate all $\binom{121}{6}=3\,843\,323\,484$ sets without symmetry reduction. Of 664 dominating placements, 320 are nonorthodox. All 320 have split $3+3$. Here the question concerns exactly six queens, although five already suffice to dominate $Q_{11}$.

\lead{proof}{Proof for nonorthodox placements}
After $Q_{11}$ there are three disjoint classes. In each, split the empty columns and rows by parity. Their intersections must be covered by the diagonals of queens of the same colour. An imbalance forces equality in the grid bound for both minority grids. Conditions on the means, reflections and second moments eliminate the remaining possibilities.
\roadmap{Part}{Board order}{Required split}{Proof begins}{Disjoint cases for $n\ge13$.}
For $4m+1$, Part II separates the cases by the dimensions of the rectangles. The branch with dimensions differing by six admits an analytic argument throughout, including $Q_{21}$ and $Q_{37}$. For $8h+3$, Part III excludes imbalance analytically for $h\ge10$ and by a finite check for $2\le h\le9$. Together with Part I this proves the implication for nonorthodox placements. The converse follows from $s\le2$ in the orthodox case and $\lfloor k/2\rfloor\ge3$.\hfill$\square$

\lead{reproduction}{Scope of verification}
Extract \texttt{Hetman-Odd-Order-Verification.zip} and run \texttt{python3 -IB replay.py} in the directory containing \texttt{replay.py}. The script requires Python 3.10 or later and a C++20 compiler. It compares 19 outputs with the supplied logs, ignoring timings. Two searches may examine different numbers of covers for the same geometry. Their counts are not additive. Both rely on the geometric conditions proved in the text. Eight auxiliary algebraic lemmas were checked separately in Lean 4.35.0. The formalisation covers selected steps of the proof.

\pdfbookmark[0]{Author contribution}{credit}\subsection*{Author contribution}
I formulated the research questions, set the computational objectives and established the criteria for accepting a proof. I direct the research through sustained dialogue with Astra (initially version 6.2, then 6.3 Ultra), which I adapted to the project and use to formulate conjectures, develop arguments and write and verify computational code. I question assumptions, identify gaps and decide which directions to pursue. In particular, I initiated the search for generalisations to families of odd-order boards and the comparison of the results with earlier theorems. I take responsibility for selecting the results for publication, interpreting them and determining the final content of this paper.

\maj{I}{I. n congruent to 7 (mod 8)}{Board order $n\equiv7\pmod8$}
\textbf{Theorem.} Let $m\ge4$ be an even integer. If exactly $2m$ queens on distinct squares dominate $Q_{4m-1}$ and the placement is nonorthodox, then exactly $m$ queens stand on each colour.

The colour of $(x,y)$ is given by $x+y\bmod 2$. Columns $x$ and rows $y$ are indexed from zero. Each square must be occupied or share a row, column or diagonal with a queen. Mutual attacks are allowed. A placement is orthodox if it occupies all rows of one parity and all columns of one, possibly different, parity. The extreme empty rows and columns determine the frame.

Davies \cite[Theorem~2.3]{odd} proved that for $m\ge2$ the smaller colour class in a nonorthodox placement has size $m-1$ or $m$. In particular, a nonsquare frame with odd longer span forces equality. See also \cite[Corollary~3.3]{cert} for additional cases. We exclude $m-1$ for every frame shape when $m\ge4$ is even. For $m=4$ we use $\gamma(Q_{15})=9$ \cite[§5]{small}. Henceforth $m\ge6$. Suppose for a contradiction that the colour classes have sizes $m-1$ and $m+1$.
\section{Reduction to two grids}
Let $n=4m-1$, $b=2m-1$, $h=m/2$, $g=m-1$ and let $z$ count the queens on squares with even coordinate sum. Assume the extreme colour split. The minority and majority classes contain $g$ and $m+1$ queens, respectively. Let $X,Y$ be the sets of empty columns and rows. Diagonals with labels $D=y-x$, $S=y+x$ must cover their Cartesian product. If the empty lines have both parities on only one axis, the minority must cover at least $2m-1$ targets on a single line, exceeding its capacity of $2m-2$. If neither axis has both parities, the placement is orthodox. Thus all four classes are nonempty.\par
We use Lemma 6 of Davies \cite{grid}, citing this paper as D below. If a grid of size $u\times v$ is covered by the diagonals of $k$ queens, then $\lceil u/2\rceil+\lceil v/2\rceil\le k+1$. In the equality case, the mean of each coordinate set of even cardinality equals the mean of the corresponding coordinates of the queens. For the two minority grids the sum of all four ceilings is at most $2m$. Each axis contributes at least $m$, so both inequalities are equalities. Each axis has $2m-1$ or $2m$ empty lines. In the latter case both classes have even cardinality. If both axes have $2m$ empty lines, exactly $2m-1$ rows and as many columns are occupied. We treat this case separately in Appendix B and consider the remaining cases here.\par
After transposition if necessary, $|X|=2m-1$. Let $C,H$ be the classes of empty columns of even and odd \textbf{cardinality}, respectively. Write $p=|C|$, $q=2m-p$. If $|Y|=2m$, let $R$ be the row class forming a minority grid with $C$ and $T$ the other class. If $|Y|=2m-1$, define $R,T$ as for $C,H$. Only in this latter case can we deduce in this way that the indices in $C,R$ have opposite parities. Indeed, the total number of odd empty indices on the two axes is odd, since each occupied line contains a single queen and an odd number of queens lie on odd squares. In type I the parities of $C,R$ depend on the minority colour. The ceiling equalities and the two possible colour assignments give the following table.\par
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}cccccc@{}}\toprule
{\textbf{Type}} & {\textbf{Size of $Y$}} & {\textbf{$z$}} & {\textbf{Sizes of $C,R,H,T$}} & {\textbf{Minority}} & {\textbf{Majority}}\\\midrule
I & $2m$ & $m\pm1$ & $p,q,q-1,p$ & $C\times R,H\times T$ & $C\times T,H\times R$\\
II & $2m-1$ & $m-1$ & $p,p,q-1,q-1$ & $C\times T,H\times R$ & $C\times R,H\times T$\\
III & $2m-1$ & $m+1$ & $p,q,q-1,p-1$ & $C\times R,H\times T$ & $C\times T,H\times R$\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Grids of both colours after transposition if needed.}\end{minipage}\par\smallskip
The majority grids give $p,q\le m+2$. Hence $\{p,q\}$ is either $\{m\}$ or $\{m-2,m+2\}$. We translate the origin to the means $t_x,t_y$ of $C,R$, which are also the minority means. We make no coprimality assumption on $m-1$ and $m+2$.\par
\section{Symmetry by coefficient comparison}
Let $F,G$ be the monic polynomials whose roots are the differences and sums, respectively, of the translated coordinates of the minority queens. A subscript $r$ on a polynomial denotes the coefficient of the power $r$ below its degree. In types I and III we consider the full grid $p\times q$. In type II the two actual grids have sizes $p\times(q-1)$ and $(q-1)\times p$. For each shortened axis, we multiply its polynomial by a monic linear factor whose root is the negative sum of its coordinates. This gives the full degrees $p,q$ and $q,p$, with zero sums. We show in each case that the polynomials of the completed axes are even and that the minority label polynomials $F,G$ are identical and odd.\par
All polynomials are monic and roots are counted with multiplicity. For the completed axis polynomials $U,V$ in $x,y$, reduce $F(y-x)G(y+x)$ modulo $U(x),V(y)$. By induction on the distance $r$ below the top degree, we prove that the corresponding homogeneous components of the remainder vanish through $r=\max(p,q)$, that the coefficients of odd weight in all four polynomials vanish and that $F_r=G_r$ at even weights. For a full grid the remainder vanishes by interpolation. For the two shortened grids, once higher components vanish, the coefficients of the current component within the actual grid dimensions must vanish. Indeed, further reduction by the actual axis polynomials, which divide the completed ones, lowers the degree. We do not assume coverage of the added points.\par
Weight 0 vanishes by the parity of the exponents in $(y^2-x^2)^g$, and weight 1 by the means. For $i+j=2g-r$ within the rectangle of full degrees, the new coefficients contribute
\[(F_r+(-1)^iG_r)A_i+U_r B_j-V_r B_i,\qquad
B_i=[z^i] (1-z^2)^g,\quad
A_i=[z^i] (1-z)^{g-r}(1+z)^g.\]
For $r>g$ omit the first term. The axis terms arise from a single reduction of the leading component, using $B_{2g-j}=-B_j$. At an edge where no reduction occurs, the corresponding coefficient $B$ vanishes because its index is odd. All contributions from earlier weights are even in both variables, including after reduction by the known parts of the axis polynomials. On a full grid or a grid shortened along $y$, all odd $i$ in $[p-r,p-1]\cap[0,2g-r]$ are visible.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}For even $r\le g$, when $r=2$ take $i=p-1$, giving $A_i=2(-1)^{(p-2)/2}\binom{g-2}{(p-2)/2}\ne0$. For $4\le r\le g-1$ except $(g,p,r)=(5,8,4)$ there are two odd indices two apart, so Lemma 10(2) of D applies. We compute the exception below. Thus $F_r=G_r$. The missing coefficient at $j=q-1$ has both exponents odd and hence also vanishes. The same holds after transposition. For $r>g$ with $r$ even, parity alone suffices.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}For odd $3\le r\le g$ and odd $i$, compare $A_i$ with $B_{i+r}=-B_j$. For $r=3$ and $i=2u-3$ their ratio is $u(u-1)(3g+2-4u)/(g(g-1)(g-2))$. Its forward difference in $u$ is $6u(g-2u)/(g(g-1)(g-2))\ne0$, since $g$ is odd. For $5\le r\le g-2$ the interval contains three consecutive odd indices, and we apply Lemma 10(3) of D. For $r=g\ge5$ at least two consecutive odd indices remain. Then $A_i=\binom gi>0$, whereas the signs of $B_{i+g}$ alternate. We obtain $F_r-G_r=U_r=0$. Transposition replaces $D$ by $-D$. The transposed full grid has first axis of size $q$. In type II the transpose of the second grid has first axis of size $p$. In both cases the corresponding comparison gives $F_r+G_r=0$ and the vanishing coefficient of the first axis whenever it exists. Thus $F_r=G_r=0$. On either shortened grid, written with its full axis first, if $r\le q$ take $i=p+1-r$ and $j=q-3$. These indices satisfy $i+j=2g-r$, $0\le i<p$ and $0\le j<q-1$, since $r\le g\le p+1$ and $q\ge4$. Now $B_i\ne0$ and $B_j=0$, so $V_r=0$ from an actual grid equation. All missing equations are thus satisfied.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}For odd $r>g$ the only possibility is $r=g+2$ on the axis of size $g+3$. With the longer axis first, $i=1,j=g-3$ suffices.\par
For the smallest rectangle, $m=6$, $g=5$, $\{p,q\}=\{4,8\}$, when $r=4$ and $p=4$ we may take $i=1,3$. For $p=8$ only $i=5$ is available since $2g-r=6$. Then $A_5=[z^5](1-z)(1+z)^5=-4\ne0$, as required. For $r=5$ take $i=1,3$ or $3,5$, respectively. For $r=7$, placing the longer axis first, take $i=1,j=2$.\par
This proves symmetry. The means $t_x,t_y$ are integers since each of $C,R$ is symmetric and consists of indices of a single parity. Both minority families have the same labels $\{0\}\cup(\pm L)$, where $L$ consists of $h-1$ distinct positive even integers. Distinctness follows from the perimeter of an actual grid with at least $4g-2$ boundary targets. A repetition in both identical families would allow at most $4g-4$ hits. The presence of zero determines the parity.\par
On each axis, the minority has $h-1,h$ queens of the two coordinate parities in some order. To see this, choose the two index parities defining one minority grid and let $w$ count queens with these parities. Adding the queen counts in the two selected axis classes gives $2w+m+1$. In type I, for $C,R$ this is $2m-P-Q+\delta$, where $P,Q$ are the original parities and $\delta$ indicates whether the repeated row has parity $Q$. In type III the sum for $C,R$ is $2m-1$. In type II the sum for $C,T$ is $2m+1-2P$. In every case $w\in\{h-1,h\}$. After translation the number of minority queens with odd coordinate on each axis is even, since their coordinates sum to zero.\par
\section{Completion and zero}
When $p=m+2$ in types I and II, the majority square $C\times T$ or $C\times R$ has the same centre by Lemma 6 of D. In type I the mean of $T$ follows from the equality for $H\times T$. By Lemma C.1 of D the square would require a zero label, contradicting the odd parity of the majority labels. In types I and III we may independently adjoin reflected indices missing from either axis of the grid $H\times T$, since the minority diagonal families are identical and symmetric. The ceiling bound permits at most one addition per axis. A class of odd cardinality without zero gains exactly one index, while a class containing zero is already symmetric. In type II symmetry of the completed polynomial gives the same conclusion, since zero is the only possible double root. Reflections now give coverage of all added points.\par
In type III with $p=m+2$, the class $H$ cannot contain zero since $|T|=m+1>g$. Thus $H$ is completed by some $a\ne0$, with $|a|\le n-1$ since $-a$ is an actual coordinate. Applying Lemma 6 of D to the majority grid $C\times T$ shows that the majority $x$-coordinates sum to zero. Since each occupied column contains a single queen, the sum of the coordinates of all queens is $n(b-t_x)+a$, a contradiction. Transposition likewise excludes $q=m+2$.\par
The completed minority grids are therefore two squares of size $m\times m$ or, after rotation as necessary, two rectangles of size $(m-2)\times(m+2)$. We treat the completions as multisets, in which zero may occur twice. For radii $x,y\ge0$, coverage for both signs of each coordinate is equivalent to
\[x=y \quad\text{or}\quad |x-y|\in L\quad\text{or}\quad x+y\in L. \tag{1}\]
In a square with one full axis, zero on the other would require $m$ labels on the full axis. In the absence of zero, both axes have the same maximum $A$. Otherwise the larger maximum would require a hit in each of $h$ disjoint pairs $A\pm x$ from the other axis. Hence both axes equal
\[\pm\{A-v:v\in W\},\qquad W=\{0\}\cup L. \tag{2}\]
In particular $W\subset[0,2A)$ and $2A\notin W+W$. Zero remains possible in type III if both shortened classes equal $\{0\}\cup(\pm L)$. Indeed, zero in one such class forces this equality in the other, and then conversely. We exclude this possibility below.\par
\section{Two rectangles sharing a label set}
\textbf{Lemma.} Suppose two symmetric rectangles as in §3, with coordinate parities differing between rectangles, satisfy (1) with a common $L$. The smaller axes are full sets, and at most one larger axis may have a double zero. Then $L=\{d,2d,\ldots,(h-1)d\}$, where $d=\min L$.\par
Consider one rectangle. Let $A$ be the maximum on the larger axis and $B$ that on the smaller axis. In the absence of zero we have $A>B$, since $B\ge A$ leaves at least $h$ distinct pairs $B\pm x$ to cover. With a double zero the smaller axis must be $\pm L$, so $B=\max L$. For $B>A$ we have $h$ pairs. For $B=A$ the remaining $h-1$ pairs cannot use the label $B$, so again there are too many pairs.\par
For $A>B$ each positive $x$ on the smaller axis selects exactly one label $A\pm x$. Thus the smaller axis is $\pm\{A-l:l\in L\}$, with $A-B\le l\le A+B$ for all $l\in L$ and $2A\notin W+W$. At the side indexed by $B$, the larger axis is contained in the union of the pairs $\pm B,\pm(B-l),\pm(B+l)$. The last pair is possible only for $l=A-B$. Without it we would have too few indices, at most $2h$ instead of $2h+2$, or in the presence of zero at most $2h-1$ distinct indices instead of $2h+1$. Thus $A-B=d$ and the larger axis is precisely
\[\{\pm A\}\cup \pm\{A-d-v:v\in W\}. \tag{3}\]
On an axis containing zero, the two signs of zero denote the same actual index. In particular, in the rectangle without zero, $2A-2d\notin W+W$.\par
Fix a rectangle without zero. In type I one grid is full. In type II two added zeros would require the same parity in two distinct classes, which is impossible. In the chosen rectangle take coordinates $A-t$ and $A-2d$ for $t\in L$. By (1), $|t-2d|\in W$ or $|2A-2d-t|\in W$. For a nonnegative argument the second alternative is excluded by (3). A negative argument has absolute value less than $d$, since $t< A+B=2A-d$. Equality $t=A+B$ would imply $t+d=2A$. We obtain
\[|t-2d|\in W\qquad (t\in L).\]
In particular, no element lies strictly between $d$ and $2d$. By descent, $W/d$ consists of initial segments of the even and odd nonnegative integers. Put $M=\max(W/d)$. If $M-1\notin W/d$, the coordinates $A-Md$ and $A-d$ require $|2A-(M+1)d|\in W$ in both rectangles. Thus both values of $2A/d$ are integers. Since $d$ is even and the maxima have opposite parities, $2A/d$ is even for one maximum. Yet $(W+W)/d$ contains every even integer from 0 to $2M$, by adding elements of the parity of $M$ and including zero. Hence $2A/d\ge 2M+2$, requiring a label of at least $(M+1)d$. This contradiction proves the lemma.\par
For squares without zero and $h\ge4$, use the common-label lemma in B6 with $T=W$. Each of the two opposite-parity maxima $a$ satisfies $W\subset[0,2a)$ and $2a\notin W+W$ by (2). Apply (1) at $a-v,a-w$ for $v,w\in W$ to obtain (B.3), which is the remaining hypothesis of the lemma. Thus $L$ has the same progression form. For $h=3$ the finite check allows arbitrary $L$ in this branch. Consider a square with two double zeros, the exceptional case in type III. If $v>d$ lies in $L$ and $v-d\notin L$, condition (1) on the shortened classes requires $v+d\in L$. On the full square (2), however, the pair $A-v,A-d$ gives $2A-v-d\in W$, since a negative argument would have absolute value below $d$. This would imply $2A\in W+W$. Thus $L$ is again an arithmetic progression.\par
Every double zero therefore forces the entire class $\{0\}\cup(\pm L)$ among the actual empty indices of one axis. In a rectangle this follows from $B=\max L$ and (3). If $4\mid d$, both coordinates of every minority queen are even, contradicting §2. If $d\equiv2\pmod4$, each \textbf{even} minority coordinate is a multiple of $d$, since it is half the sum or difference of two multiples of $d$. Its absolute value is at most $(h-1)d$, so it lies on an empty line. The minority must have at least $h-1$ even coordinates on each axis. This excludes double zeros in all types.\par
\section{Step size two and distance from the centre}
For squares we choose the majority grid $C\times T$ in type I, $C\times R$ in type II, and $C\times T$ in type III. For rectangles we choose the larger grid, $H\times R$ in type I or $H\times T$ in type II. After completion this grid is the product of two sets of coordinates, each with $r$ positive radii. For squares $r=h$, and for rectangles $r=h+1$. The actual grid lacks at most \textbf{one sign of one radius} in total for squares, or at most one such sign per axis for rectangles. On each axis the number of deletions plus the number of excess occurrences of queen coordinates is at most one.\par
We prove that $d=2$ for $m\ge24$. Every coordinate of a minority queen is a multiple of $d/2$. We rule out $4\mid d$ as in §4 and $d\ge10$ by $m-1>\lceil n/5\rceil+1$. It remains to rule out $d=6$. On each chosen axis all radii are congruent up to sign modulo three by (2) or (3). They cannot be divisible by three, since at least $m-1$ empty indices and at least $m-2$ indices occupied by the minority would together exceed $\lceil n/3\rceil$. Thus before deletions each axis has $r$ indices in each of the residue classes 1 and 2.\par
Let $f_i,g_i$ count the majority labels $D,S$, respectively, of residue $i$, with multiplicity. For the four subgrids given by residues 1 and 2, the sum of the four perimeter bounds requires at least $4(2r-2)-2a$ lines, where $a$ is the number of deletions. In this sum $f_0,g_0$ each occur twice and the remaining counts once each. Hence
\[2m-12\le 4(2r-2)-2a-2(m+1)\le f_0+g_0\le \lceil n/3\rceil+3.\]
The last bound holds because only a queen with both coordinates divisible by three can contribute twice. On either axis at most $\lceil n/3\rceil+1-(m-1)$ such coordinate occurrences are available outside the minority. The contradiction from $m=24$ onwards completes the adaptation of D, §E.5.\par
For $d=2$ the radii on the two axes form the progressions $A-2i$, $B-2j$, $0\le i,j<r$, with $A>B$ after interchanging the axes if necessary, and $\Delta=A-B$ odd. In (2) this follows from $2A\notin W+W$, and in (3) from the analogous exclusion of $2(A-d)$, since there is no double zero.\par
We have $B\ge3r-3$. Indeed, both coordinates of every minority queen lie in $[-m+2,m-2]$. The parity of $B$ occurs among the coordinates of at least $h-1$ such queens on that axis. There are $B-2r+1$ indices of that parity with absolute value strictly below $B-2r+2$, and a deletion or repetition can add at most one occurrence. All indices of that parity with absolute value from $B-2r+2$ to $B$ are empty in the completed grid, and $B\ge 2r-1>m-2$. Thus $B\ge2r+h-3$. For $r=h+1$ we must still rule out $B=3h-1$. Equality would require exactly $h-1$ queens of the minority to use that parity. This must be the parity of $h$, since the number of odd minority coordinates on this axis is even. But $3h-1$ has the opposite parity.\par
\section{Concentration of majority labels with missing signs}
Assume $m\ge30$. The following count requires no symmetry of the diagonals occupied by the majority. For fixed signs $\epsilon,\eta\in\{\pm1\}$ consider the squares
\[(x,y)=(\epsilon(A-2i),\eta(B-2j)),\qquad 0\le i,j<r.\]
Let $\ell_z$ be the number of coordinates deleted for the sign pair $z=(\epsilon,\eta)$, so $0\le\ell_z\le2$. Each deleted coordinate affects two sign pairs. Thus $J=\sum_z\ell_z\le2$ for squares and $\le4$ for rectangles.\par
In the triangle $i\le j$ put $k=j-i$, $s=i+j$. The labels of the squares have absolute values
\[\alpha_k=\Delta+2k,\qquad \beta_s=A+B-2s.\]
Within a given sign pair all $\alpha$ labels belong to one family and have the same sign, and likewise for $\beta$. With $D=y-x,S=y+x$ the possibilities are as follows.\par
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccc@{}}\toprule
{\textbf{Signs}} & {\textbf{First label}} & {\textbf{Second label}}\\\midrule
$+,+$ & $D=-\alpha_k$ & $S=\beta_s$\\
$-,-$ & $D=\alpha_k$ & $S=-\beta_s$\\
$+,-$ & $S=\alpha_k$ & $D=-\beta_s$\\
$-,+$ & $S=-\alpha_k$ & $D=\beta_s$\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Diagonal labels for the four sign pairs.}\end{minipage}\par\smallskip
Every combination of family and sign therefore occurs once in each label column. Moreover, $\beta_{2r-2}\ge\alpha_{r-1}$ since $B\ge3r-3$. Only the last terms can coincide. The second label attains this value only at $i=j=r-1$. As a first label of the same sign and family it occurs in a different sign pair. We count it only once.\par
For each sign pair and parity $p$ of $k$, let $t_{zp}$ count the unoccupied first labels of that parity with $0\le k<r$. Let $u_{zp}$ count the distinct occupied second labels with $s$ of that parity, excluding any overlap with the first list. Put
\[E=2(m+1)-4r=\begin{cases}2&r=h,\\-2&r=h+1.\end{cases}\]
The sum of $u_{zp}-t_{zp}$ over all pairs and parities is at most $E$. Additional distinct labels outside these lists also count towards this bound. Repetitions cannot improve it.\par
If $t=t_{zp}>0$, let $k$ be the first missing index of this parity. It forces the second labels with indices $k,k+2,\ldots,2r-2-k$, allowing for the loss of at most $\ell_z$ targets and the possible overlap at the last term. Thus
\[t\le\left\lceil\frac{r-k}{2}\right\rceil,\quad
 u_{zp}\ge r-k-\ell_z-[k=0],\quad
 u_{zp}-t\ge\left\lfloor\frac{r-k}{2}\right\rfloor-\ell_z-[k=0]. \tag{4}\]
For each sign pair the two differences sum to at least $-\ell_z$, and each is at least $-1$. This is immediate for $\ell_z=0$. For $\ell_z=1$ only $k=r-1$ permits a negative value. For $\ell_z=2$ at $k=r-1$ we use $t=1,u\ge0$, and (4) elsewhere. No first label can be missing at $k=0$. Otherwise, including the other parity and the remaining sign pairs, the sum would be at least $\lfloor r/2\rfloor-2-J>E$.\par
For $\Delta\ge3$ consider $k=-1$. Labels of absolute value $\Delta-2$ lie outside both lists. If a sign pair lacked such a first label, we would have $u_{z1}\ge r-1-\ell_z$ and $t_{z1}\le\lfloor r/2\rfloor$. The total would be at least $\lceil r/2\rceil-2-J>E$. All four additional labels are therefore required. Since $4-J\le E$ is necessary, only squares with $J=2$ remain. For $\Delta\ge5$ we repeat the argument at $k=-2$. If one label were missing, the total including the previous four would be at least $4+\lfloor r/2\rfloor-3-J>E$. If all four are present, the lower bound $8-J$ also exceeds $E$. Thus $\Delta=1$ or $\Delta=3$, the latter only for squares.\par
Let $M=\sum t_{zp}$ and $c=2(\Delta-1)\in\{0,4\}$. Having excluded $k=0$ as a missing index, we obtain $u_{zp}\ge2t_{zp}-1-\ell_z$ from (4). For $k$ of parity opposite to that of $r-1$ we have the stronger bound $u_{zp}\ge2t_{zp}-\ell_z$, since $r-k$ is then even. Both inequalities also hold when $t=0$. Summing gives
\[E\ge c+M-4-2J,\qquad M\le E+4+2J-c.\]
Set aside one occurrence of each of the $4r-M$ occupied first labels and of the $c$ forced additional labels. Of the $2(m+1)$ occurrences, $E+M-c\le2E+4+2J-2c$ remain. For a square with $\Delta=1$ at most 12 remain, and all labels set aside have absolute value at most $m-1$. In the other cases at most 8 remain, and the labels set aside have absolute value at most $m+1$.\par
\section{A second-moment contradiction}
Discard every queen with at least one majority label occurrence that was not set aside. At least $v=2m-a$ queens remain, where $(a,w)=(12,m-1)$ or $(8,m+1)$ in the two cases of §6. They occupy at least $v$ distinct indices on one axis and at least $v-1$ on the other. With $F(x)=x^3-x$, the sum of the squared distances of $x$ distinct integers from any origin is at least $F(x)/12$, as follows by summing squared pairwise distances. Since $(y-x)^2+(y+x)^2=2x^2+2y^2$, we obtain
\[2F(v)+2F(v-1)\le
24\sum_{j=0}^{m-2}(-m+2+2j)^2+
48\sum_{\substack{1\le i\le w\\i\ {\rm odd}}} i^2. \tag{5}\]
The left side minus the right side is a cubic in $u=(m-30)/2$. Its coefficients in the basis $1,u,\binom u2,\binom u3$ are $(18000,28344,7680,768)$ and $(89544,41976,8832,768)$, respectively. These follow from four consecutive values or directly from the sum of squares formula. Indeed, the right side of (5) equals $8F(m-1)+8F(w+1)$. Substitution gives the respective differences
\[\begin{aligned}
18\,000+24\,760u+3\,456u^2+128u^3,\\
89\,544+37\,816u+4\,032u^2+128u^3.
\end{aligned}\]
Both polynomials are positive for $u\ge0$. This contradiction completes the proof in this range without enumerating boards.\par
\section{Finite verification}
The program \texttt{check.py} handles types I, II and III. It generates candidates from $m$ alone. The appendix treats case B+ separately. Since several letters are reused here, the table gives the classes of §1 in the notation of the program after translation and any reflections of the axes.\par
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccccc@{}}\toprule
{\textbf{Type}} & {\textbf{$C$ in §1}} & {\textbf{$R$ in §1}} & {\textbf{$H$ in §1}} & {\textbf{$T$ in §1}}\\\midrule
I & $C$ & $E$ & $O\setminus\{a\}$ & $R$\\
II & $C$ & $R$ & $O\setminus\{a\}$ & $E\setminus\{c\}$\\
III & $C$ & $C$ & $O\setminus\{a\}$ & $O\setminus\{c\}$\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Program notation for the classes of §1.}\end{minipage}\par\smallskip
In type I the sets $C,E$ in the program have the same parity after translation. The minority grids are $C\times E$ and $(O\setminus\{a\})\times R$. Since $c=0$ and $0\notin R\cup E$, we have $Y=R\cup E$.\par
1. For $m=6$ we enumerate all sets $L$ of $h-1$ positive even integers at most $3b$. For $m\ge8$ it suffices to use the multiples of $d$ from §4, and from $m=24$ onwards only $d=2$ is needed. Each maximum $A$ is at most $2b$, since at least one sign occurs on the board. At most one radius in a class can exceed $b$. In that case its positive sign is the missing one after reflection. The label $A\pm x$ has absolute value at most $3b$ since $x\le b$. We reflect the entire board independently along each axis.\par
2. We generate the classes by (2) and (3) and check (1). In the code $C,E$ denote the small and large classes of one parity, respectively, and $R,O$ those of the other. For squares $C=E$ and $R=O$. Both parities for the first class are considered. In I and II we take $X=C\cup O$ with one $a>0$ removed. We use all of $Y=R\cup E$ in I and remove one $c>0$ in II. In III both $X,Y$ are obtained from $C\cup O$ by removing $a,c$, respectively, from $O$. Transposition allows us to assume $a\le c$. The program allows \textbf{both occurrences of the same maximum of class $O$ to lie outside the board}.\par
3. On the fixed majority subgrid $C\times R$ in I and II or $(O\setminus\{a\})\times C$ in III, we reject a candidate if we find a matching of more than $2m+2$ targets with pairwise distinct sums and pairwise distinct differences. After the deletions we repeat the matching test on all actual majority targets. For the minority we check that the interval from $-\max L$ to $\max L$ has enough available coordinates of each parity as required by §2. Moreover, every label of $D$ and $S$ must have a partner in the other family giving a point off the empty lines. The number of distinct possible indices on each axis must be at least the number of minority queens less the allowed repetition.\par
4. For every actual majority target we join its difference vertex and sum vertex by an edge. We enumerate all inclusion-minimal vertex covers $D_0,S_0$ with at most $m+1$ vertices on each side. For each difference with an uncovered edge, either select the difference or select all its neighbours. In the latter branch those neighbours remain necessary. Finally, each selected difference must have a neighbour outside $S_0$. Every actual placement contains such a cover. A variant of §7 already excludes some covers at this stage. For $r=m+1-\#D_0$, $s=m+1-\#S_0$, at least $v=2m-r-s$ queens remain after discarding all occurrences not set aside and their queens. The right side of (5) can now be replaced by $12(4P(L)+P(D_0)+P(S_0))$, where $P$ denotes the sum of squares. For types II and III we may use $4F(v)$ on the left.\par
5. We check the missing label occurrences with multiplicity. The translated coordinate ranges of the board have the form $[e_i-b,e_i+b]$ and contain $X,Y$, respectively. We consider all such integral offsets $e_i$. The minority colour requires their sum to be even in II and odd in III. In I we take $c=0$ and consider every admissible repeated row $u$. In II and III we formally put $u=0$. We have
\[T_x=ne_x+a,\quad T_y=ne_y+c+u,\quad
 d'=T_y-T_x-\sum D_0,\quad s'=T_y+T_x-\sum S_0.\]
The sum of squares of the missing labels in both families must be
\[W=2\left(2P([-b,b])+n(e_x^2+e_y^2)-P(X)-P(Y)+u^2\right)-4P(L)-P(D_0)-P(S_0).\]
Initially we bound each missing label by the extreme sums or differences of the coordinate ranges of the board and require it to be odd.\par
Oddness gives $W\equiv r+s\pmod8$, $d'\equiv r\pmod2$ and $s'\equiv s\pmod2$. If a family has no missing labels, the required sum of its missing labels must be zero. The two sums restrict the range of $u$. We then admit only values attainable from occupied coordinates, including for $D_0,S_0$. We seek completions with the prescribed cardinalities, sums $d',s'$ and combined sum of squares $W$. For two numbers with sum $d$ and sum of squares $v$, the quantity $2v-d^2$ must be the square of their difference. For larger sets with multiplicities we try each possible minimum, remove one occurrence and recurse. No case required assigning individual queens to surviving labels.\par
The last column of Table 4 in Appendix A contains no survivors. This excludes types I, II and III for every even $m$ from 6 to 28. For $m\ge30$ the same types are excluded by (5). For one repetition on each axis we invoke Theorem B+ proved in Appendix B. This exhausts the cases of §1 and proves the theorem.\hfill{\setlength{\fboxsep}{2.4pt}\fbox{}}

\sectiontitle{Appendix A}{Computational results and checks}
Table 4 counts geometries after the first matching test, after both minority tests and after the matching test on the full graph. The next column counts minimal covers. The final two columns count candidates reaching the coordinate range test after preliminary checks on sums and squares, and candidates passing all completion tests. These are counts of intermediate candidates. No orbit count is implied.\par
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{}}\toprule
{\textbf{$m$}} & {\textbf{Geometries}} & {\textbf{Minority}} & {\textbf{Full graph}} & {\textbf{Covers}} & {\textbf{Range tests}} & {\textbf{Survivors}}\\\midrule
6 & 885 & 543 & 376 & 1414 & 26 & 0\\
8 & 1735 & 946 & 616 & 2312 & 26 & 0\\
10 & 2877 & 1732 & 1110 & 3910 & 30 & 0\\
12 & 4957 & 3047 & 1812 & 6060 & 48 & 0\\
14 & 7373 & 4422 & 2556 & 8188 & 22 & 0\\
16 & 11048 & 6738 & 3730 & 11520 & 26 & 0\\
18 & 15755 & 9726 & 5214 & 15608 & 28 & 0\\
20 & 20759 & 12609 & 6668 & 19428 & 26 & 0\\
22 & 27747 & 17032 & 8810 & 25070 & 30 & 0\\
24 & 27359 & 13593 & 6710 & 18700 & 0 & 0\\
26 & 34489 & 17144 & 8374 & 22910 & 0 & 0\\
28 & 42757 & 21263 & 10292 & 27696 & 0 & 0\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Results for types I, II and III for even $m$ from 6 to 28.}\end{minipage}\par\smallskip

The lower bound on $m$ matters. For $m=2$ the squares $(0,0),(2,4),(3,5),(5,2)$ give a nonorthodox cover of $Q_7$ with $z=3$. The empty columns are $1,4,6$ and the empty rows are $1,3,6$. Both parities occur on each axis. Of the $\binom{49}{4}=211\,876$ placements before symmetry reduction, 86 cover the board. Of the 60 nonorthodox covers, 44 have split $2+2$ and the remaining 16 have $z=3$.

The distinct parities of the two maxima in §4 matter. For a single rectangle the radii $\{2,6,10,14,22\}$ and $\{2,6,10,14,18,22,26\}$ with $L=\{4,12,20,28,36\}$ satisfy (1), although $L$ does not consist of consecutive multiples of 4.

A separate C++ implementation retains the symmetry and maximum-radius assumptions. It omits the preliminary minority availability filter and the bound of §7. For $m=6,8,10$ it allows arbitrary $L$ in the stated range. For $m\ge12$ it tests all admissible even steps. At each translation it recovers the occupied coordinates by complementing the empty lines. It computes the attainable sums of squares of missing labels in each family separately and checks whether they can sum to $W$.

For comparison we retained the type, $L,X,Y,D_0,S_0$ and the multiplicity of each record. The C++ code rejects geometries of span at least $n$ on either axis at an earlier stage. Every other cover in the first run also occurred in the second. The counts refer to graph covers, not queen placements. Neither implementation produced a survivor. The comparison concerns the finite step under the common geometric assumptions.

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrr@{}}\toprule
Range & Python & Too wide & Matched & C++ & Survivors\\\midrule

$m=6,8,\ldots,28$ & 162\,816 & 318 & 162\,498 & 393\,056 & 0\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Cover counts in two implementations for types I, II and III.}\end{minipage}\par\smallskip

As a further check, $12\,040$ systems from §2 were tested for odd $g$ from 5 to 89, with $6\,020$ systems each for the full grid and for the pair of shortened grids. All had the required rank. For arbitrary $g$ we use the algebraic argument of §2.

\sectiontitle{Appendix B}{One repeated coordinate on each axis}
\textbf{Theorem B.} Let $m\ge4$ be an even integer, $n=4m-1$ and $k=2m$. Suppose that \textbf{exactly $k=2m$ queens on distinct squares} dominate the $n\times n$ board. We number the coordinates from zero. The queens occupy exactly $k-1$ distinct rows and $k-1$ distinct columns. There are $z=m-1$ or $z=m+1$ queens on squares with even $x+y$ and $k-z$ on the remaining squares. We impose no restrictions on diagonal multiplicities. Then the following conditions hold.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}Each axis has $m$ empty indices of each parity. After translating the origin to the centre of the frame, the full sets of empty indices on the two axes coincide and are symmetric about zero. The frame is a square of even span at least $2m$.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}Each diagonal family has at least $k-1$ distinct labels.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}If $z=m-1$, the frame and the board have the same centre and necessarily \textbf{$8\mid m$}.\par
\hangindent=1.5em\hangafter=1\makebox[1.5em][l]{$\bullet$}If $z=m+1$, the centre of the frame is displaced from the board centre by exactly one step along one axis. Moreover, if $b=2m-1$ is the coordinate of the board centre, $t$ that of the frame centre on the displaced axis and $u$ the unique repeated coordinate on that axis, then
\[m\equiv -2(b-t)(u-b)\pmod 8 .\]
This result applies to entire classes of frames. For $z=m-1$ and $n\equiv7,15,23\pmod{32}$ it excludes all placements with these two repetitions, regardless of the position of the frame. The hypothesis $m\ge4$ remains in force.\par
\smalltitle{B1}{Two grids attaining equality}
We use \href{https://hexagonmath.org/pdf/2612.00256v2}{Davies, Lemmas 6 and C.1 and Appendix E.2}. If the diagonals of $g$ points cover a grid $C\times R$ with both factors nonempty, then $\lceil|C|/2\rceil+\lceil|R|/2\rceil\le g+1$. In the equality case, the mean of any factor of even cardinality equals the mean of the corresponding coordinates of the $g$ points. If $g$ is odd and both factors have $g+1$ elements, translation to their respective means makes the two coordinate sets equal and symmetric and the two label families equal and symmetric. These geometric lemmas apply to the individual grids. Theorem B does not require Davies's classification of entire even boards.\par
Let $C_i,R_j$ denote the sets of empty columns and rows of parities $i,j$, respectively. Each axis has $2m$ empty lines. Suppose the empty lines on one axis all have the same parity. If both parities occur on the other axis, $m-1$ queens must cover $2m$ targets on one line by diagonals. Otherwise the occupied lines on each axis have a fixed parity and all queens are of one colour. Both cases are impossible.\par
On the two minority grids we have $g=m-1$. Adding the bounds from Lemma 6 places the sum of the four ceilings between $2m$ and $2(g+1)=2m$. Thus all four cardinalities are even and both grids attain equality. If the column counts are $p,q$, the corresponding row counts are $q,p$, respectively, since $p+q=2m$. The majority grids therefore have dimensions $p\times p$ and $q\times q$, so $\max(p,q)\le m+2$. Up to relabelling, the possibilities are $(p,q)=(m,m)$ and $(m+2,m-2)$.\par
Both classes of empty columns have the same mean $t_x$, equal to the mean column coordinate of the minority queens. Similarly we obtain $t_y$ for the rows. Both means are integers. Indeed, multiplication by $g$ gives the integer sum of the corresponding minority coordinates, and multiplication by $2m$ gives the sum of the empty coordinates. Now $\gcd(m-1,2m)=1$. Henceforth we take $(t_x,t_y)$ as origin. Our labels are $D=y-x$, $S=y+x$. Each minority grid has $4g$ perimeter targets. Thus all $2g$ minority diagonals are distinct within their respective families.\par
\smalltitle{B2}{Excluding \texorpdfstring{$(m+2,m-2)$}{(m+2, m-2)}}
We need an extension of the reflection argument in \href{https://hexagonmath.org/pdf/2612.00256v2}{Davies, Appendix C}. For odd $g\ge3$, suppose a grid $X\times Y$ of dimensions $(g+3)\times(g-1)$ satisfies $X=-X$ and is covered by two families $D,S$ of $g$ labels each. Then $D=S$.\par
Let $F,G$ be the monic polynomials with roots $D,S$, respectively. Both $F(y-x)G(y+x)$ and $G(y-x)F(y+x)$ vanish on the grid by reflection $x\mapsto-x$. If $F\ne G$, let $g-r$ be the degree of their difference, where $1\le r\le g$. Up to a nonzero factor, the leading homogeneous part of the difference of the products is
\[(y-x)^{g-r}(y+x)^g-(y+x)^{g-r}(y-x)^g.\]
After multiplication by $x^a y^{r-a}$ for each $0\le a\le r$, the coefficient of $x^{g+2}y^{g-2}$ must vanish. Both exponents are below the cardinalities of the corresponding coordinate sets, and reduction modulo their monic polynomials lowers the total degree. The remainder vanishes by interpolation. Thus in
\[(1-z)^{g-r}(1+z)^g=\sum_j f_j z^j\]
all $f_j$ with odd $j\in[g+2-r,g+2]$ would have to vanish. For $r=1$, the absolute value of $f_{g+2}$ is $\binom{g-1}{(g+1)/2}>0$. For $2\le r\le g-2$, take $j=g,g+2$. Differentiation gives
\[(j+1)f_{j+1}=r f_j-(2g-r-j+1)f_{j-1}.\]
Two zero coefficients two indices apart would force the intervening coefficient to vanish, and then all preceding coefficients, contradicting $f_0=1$. For $r=g-1,g$ we have $f_g=1-g,1$, respectively. This proves the extension. By transposition, symmetry of the longer row set similarly gives $D=-S$.\par
For $(m+2,m-2)$, the larger majority square has side $m+2$ with $m+1$ queens. By Lemma C.1 both large coordinate sets and both label families are symmetric about zero. Each family has an odd number of distinct labels and hence contains zero. The two minority grids are rectangles of the preceding form in opposite orientations. Their common labels therefore satisfy $D=S=-S$. Each of these families also has odd cardinality and contains zero. Queens of both colours would lie on the same physical diagonal, which is impossible.\par
\smalltitle{B3}{One extra occurrence in each family}
It remains to consider $(m,m)$. Applying Lemma C.1 to both minority squares gives a common full set $X=-X$ of empty coordinates on the two axes. In particular, $(t_x,t_y)$ is the frame centre. Each minority diagonal family has $m-1$ distinct labels forming a symmetric set containing zero. Thus in these coordinates the minority colour has even coordinate sum. The parity of $t_x+t_y$ determines its original colour.\par
For each target in $X\times X$ with labels $d,s$, transposition and central symmetry give targets with all four sign choices $(\pm d,\pm s)$. Thus either both signs of $d$ occur among the differences or both signs of $s$ occur among the sums. Retaining only zero and complete opposite pairs in each family still covers the grid. This is the argument of Davies's Appendix E.2. Each family retains an odd number of distinct labels, at most $2m-1$. The perimeter of $X\times X$ requires at least $4m-2$ lines in total. Hence each family retains exactly $2m-1$ distinct labels, including all $m-1$ even minority labels and $m$ odd labels. Setting aside one occurrence of each leaves one extra difference and one extra sum, possibly repeated labels. They need not come from the same queen.\par
Let $b=2m-1$, $e_i=b-t_i$ for $i=x,y$, and let $u_i$ be the unique repeated coordinate on that axis in the original numbering. The sum of the translated queen coordinates on that axis is
\[T_i=n e_i+(u_i-t_i)=4m e_i+u_i-b,\]
since the empty coordinates sum to zero. The extra labels are $T_y-T_x,T_y+T_x$. Each has absolute value at most $2b+E$, where $E=|e_x|+|e_y|$. We obtain
\[4mE-2b\le |T_x|+|T_y|
 =\max(|T_y-T_x|,|T_y+T_x|)\le2b+E .\]
Hence $(4m-1)E\le8m-4$ and $E\le1$. For $z=m-1$, the sum $t_x+t_y$ is even and $E=0$. For $z=m+1$, this sum is odd and $E=1$.\par
\smalltitle{B4}{Reduction modulo eight}
Let $P=\sum_{v=-b}^b v^2$, $U=\sum_{v\in X}v^2$. Let $V$ be half the sum of the squares of the distinct labels set aside in both families. For every queen, $(y-x)^2+(y+x)^2=2(x^2+y^2)$. Subtracting the squares of the two extra labels and dividing by two gives
\[V=2(P-U)+\sum_{i=x,y}\big(n e_i^2+(u_i-t_i)^2-T_i^2\big)
 =2(P-U)-n\sum_{i=x,y}\big((n+1)e_i^2+2e_i(u_i-b)\big).\]
We have $P\equiv2m$ and $U\equiv m\pmod8$ by symmetry, since pairs of even numbers contribute zero and each odd number has square $1\bmod8$. Division by two in $V$ requires care. Applying Lemma C.1 to the full grid $X\times X$ with the two sets of labels set aside, now with $2m-1$ labels per family, shows that these sets are equal. Alternatively, their even parts already coincide by the two smaller squares, while each opposite pair of odd labels contributes $2\bmod16$. Either argument yields $V\equiv m\pmod8$.\par
Since $8\mid n+1$, we obtain $m\equiv -2\sum_i e_i(u_i-b)\pmod8$. When the centres coincide, this forces $8\mid m$. When they differ, only the correction term in Theorem B remains. This completes the proof.\par
\smalltitle{Q15}{A weaker condition on the colour counts}
The counts $z$ and $k-z$ in Theorem B already imply that there are exactly $k$ queens. Consider the weaker hypothesis for $m=4$ that seven rows and seven columns are occupied, five queens are on even squares and the number on odd squares is unrestricted. The frame conclusion for $z=m+1$ can then fail, as shown by the placement
\[(0,8),\ (0,11),\ (3,2),\ (6,2),\ (9,11),\ (9,14),\ (12,5),\ (13,1),\ (14,0).\]
This placement dominates all 225 squares. It has five queens on even squares and four on odd squares. Theorem B would require three on odd squares. The extreme empty columns are 1 and 11 and the extreme empty rows are 3 and 13. Thus the frame centre $(6,8)$ differs from the board centre $(7,7)$ on both axes.\par
\par\medskip
\textbf{Theorem B+.} For $n=4m-1$ and even integers $m\ge4$, no placement of \textbf{exactly $2m$ queens on distinct squares} dominates the $n\times n$ board, occupies exactly $2m-1$ distinct rows and $2m-1$ distinct columns, and has colour split $(m-1,m+1)$ in either order. For $m\ge18$ the proof below requires no enumeration of coordinate sets. For smaller even $m$ we give a finite computation.\par
\smalltitle{B5}{Reduction to positive radii}
We use B1 through B4. Let $h=m/2$. The common set of empty coordinates $X=-X$ has $2m$ elements and omits zero. Its positive elements, called radii, form two sets $P_0,P_1$ of $h$ even and $h$ odd numbers, respectively. Put $P_+=P_0\cup P_1$. Their maximum is at most $b-E$, since both signs of every radius must fit on both axes.\par
By Davies's Lemma C.1 on the full square, the differences and sums set aside in B3 form the same set $L=-L$. Its positive part $K$ contains $h-1$ even and $h$ odd labels. Every pair of distinct radii $p,q$ must satisfy
\[|p-q|\in K\quad\text{or}\quad p+q\in K. \tag{B.1}\]
The same criterion holds for negative coordinates, and zero covers equal radii. In particular, for $A=\max P_+$ and each $p<A$ we must choose exactly one of $A-p,A+p$. The choices for distinct $p$ are disjoint, and there are exactly $m-1$ labels. Likewise, we obtain \textbf{the same} set $K_0$ of positive even labels from $P_0$ at its maximum $A_0$ and from $P_1$ at its different maximum $A_1$. Each construction requires exactly $h-1$ labels.\par
Let
\[Z=P-2\sum_{p\in P_+}p^2-\sum_{v\in K}v^2 ,
 \qquad P=\sum_{v=-b}^b v^2 .\]
By B4, with $U=2\sum p^2$ and $V=2\sum v^2$, we have
\[E=0\ \Longrightarrow\ Z=0,\qquad
 E=1\ \Longrightarrow\ Z=n(u+1),\quad 0\le u<n . \tag{B.2}\]
In the second case we may reflect the displaced axis so that $e=1$. Then $u$ is the repeated coordinate on that axis in the original numbering, so $u-(b-1)$ does not belong to $X$.\par
\smalltitle{B6}{Common labels for two distinct maxima}
\textbf{Common-label lemma.} Let $T$ consist of zero and $h-1$ distinct positive even integers, $h\ge4$. Suppose two positive integer maxima $A_0,A_1$ of opposite parity each satisfy, with $a=A_i$,
\[T\subset[0,2a),\qquad 2a\notin T+T,\qquad
 |v-w|\in T\ \text{or}\ |2a-v-w|\in T\quad(v,w\in T). \tag{B.3}\]
Then $T=\{0,d,2d,\ldots,(h-1)d\}$, where $d$ is its least positive element.\par
In the setting of B5 take $T=\{0\}\cup K_0$. We have $P_i=\{|a-v|:v\in T\}$. The distinct positive radii bounded by $a$ give $T\subset[0,2a)$ and $T\cap(2a-T)=\varnothing$. For distinct $v,w$, (B.1) applied to $|a-v|,|a-w|$ gives the last condition of (B.3). For $v=w$ it holds because $0\in T$. Thus the lemma yields the asserted progression for $K_0$.\par
\textit{Proof of the common-label lemma.} If $v>d$ belongs to $T$ but $v-d\notin T$, then (B.3) with $w=d$ gives
\[u_a=2a-d-v\in T,\quad u_a>0,\quad v+d\notin T,\quad u_a+d\notin T. \tag{B.4}\]
A negative value would have absolute value less than $d$. Disjointness from $2a-T$ excludes zero and gives the last two exclusions. Let $0,d,\ldots,rd$ be the longest initial progression in $T$. Every element outside this progression is isolated at step $d$, meaning that neither neighbour at distance $d$ belongs to the set. Indeed, step backwards by $d$ to the first gap. Immediately above such a gap, (B.4) forbids the next upward step.\par
\textbf{Case $r\ge2$.} If $v$ lies outside the progression, also apply (B.3) with $w=2d$. If $|v-2d|\notin T$, then $u_a-d\in T$, since $u_a\ge d$. Thus $u_a$ is not isolated and has no successor, so $u_a=rd$. This would hold for both distinct maxima $a$, which is impossible. Hence
\[v\in T\setminus\{0,d,\ldots,rd\}
 \quad\Longrightarrow\quad |v-2d|\in T. \tag{B.5}\]
We cannot have $d<v<2d$. Repeated descent by $2d$ in (B.5) takes every element outside the initial progression into it. In reverse order, the first step out of the progression must reach $(r+2)d$, since $(r+1)d$ is absent. Thus every element of $T$ is a multiple of $d$, and the multipliers outside the initial progression have the parity of $r$.\par
If $(r+2)d$ were present, its partner $u_a$ in (B.4) would be either $rd$ or outside the progression. Hence $2a/d=1+v/d+u_a/d$ would be an odd integer for both maxima. Each $a$ would then be an odd multiple of $d/2$, forcing the two maxima to have the same parity, a contradiction.\par
\textbf{Case $r=1$.} Let $U=T\setminus\{0,d\}$, $l=\min U$, $w=\max U$. We have $|U|\ge2$. By (B.4), for each $a$ the reflection $v\mapsto2a-d-v$ either permutes $U$ or sends $w$ to $d$ and permutes $U\setminus\{w\}$. Only the maximum can map to $d$, since all other images are at least $d$. In the first case $2a-d=l+w$, in the second $2a-d=d+w$. Since the maxima $a$ differ, both cases occur. Applying the second reflection and then the first translates $U\setminus\{w\}$ onto $U\setminus\{l\}$ by $e=l-d=2|A_0-A_1|$. Hence
\[T=\{0\}\cup\{d+je:0\le j\le h-2\}.\]
Here $e/2$ is odd, and $e\notin T$, since otherwise $e=d$ and $r\ge2$. Apply (B.3) to the two largest terms with $2a=2d+w$. Their difference is $e$, so $|d-(h-3)e|\in T$. If this is zero, $d/e=h-3$. Otherwise the value must be of the form $d+je$, whence $2d=(h-3-j)e$. This too forces $d/e$ to be an integer, since $e/2$ is odd and $d$ is even. In either case $1\le d/e\le h-2$, so $2d\in T$, a contradiction. This proves the lemma.\par
\textbf{Sharpness of the hypothesis.} For $h=3$ take $T=\{0,2,8\}$ and maxima $6,9$. Both satisfy (B.3). Only the pair $2,8$ has a difference outside $T$, but $|2a-2-8|$ equals 2 and 8, respectively. The set $T$ is not an arithmetic progression.
\smalltitle{B7}{Forcing step two for \texorpdfstring{$m\ge18$}{m >= 18}}
Both labels of each minority queen are multiples of $d$, so its coordinates are multiples of $d/2$. If $4\mid d$, both are even. Across the two axes there would then be only $m+1$ odd queen coordinates, one per majority queen. Yet each axis has at least $2m-1$ odd indices, only $m$ of them empty. If $d\ge10$, at most one repetition gives the impossible inequality $m-1\le\lceil n/5\rceil+1$.\par
The only remaining possibilities are $d=2$ and $d=6$. In the latter case both coordinates of every minority queen are divisible by three. Neither $A_i$ is divisible by three, since otherwise the $m$ empty indices of that parity and at least $m-2$ indices occupied by minority queens would together exceed $\lceil n/3\rceil$. By B6 and sign symmetry, each parity class of empty indices therefore has $h$ entries of residue 1 and $h$ of residue 2 modulo three.\par
Consider the product of the empty even columns and the empty odd rows. The $m$ majority labels set aside in each family cover this grid. Let $f_i,g_i$ count these differences and sums of residue $i$ modulo three. Each of the four $h\times h$ subgrids in residue classes 1 and 2 requires at least $2h-2=m-2$ available lines. Hence $f_0+g_1,f_0+g_2,f_1+g_0,f_2+g_0\ge m-2$. Adding gives $f_0+g_0\ge2m-8$. A queen contributes at most one to this sum unless both coordinates are divisible by three. The column capacity allows at most $\lceil n/3\rceil+1-(m-1)$ such majority queens. We obtain
\[2m-8\le f_0+g_0\le\lceil n/3\rceil+3,\]
which is impossible for $m\ge18$. This adapts the residue argument of \href{https://hexagonmath.org/pdf/2612.00256v2}{Davies, Appendix E.5} to the labels set aside and the repeated coordinate.\par
\smalltitle{B8}{Consecutive radii and the final label}
For $d=2$, both sets of radii have the form $A_i,A_i-2,\ldots,A_i-2(h-1)$. Indeed, $A_i>2(h-1)$, since otherwise $2A_i$ would be a sum of two elements of $T$, contrary to disjointness. Denote the larger maximum by $A$, the smaller by $B$ and their odd difference by $\Delta$. The positive odd labels are of the form $\Delta+2j$ or $A+B-2j$, one for each $0\le j<h$ from the pair $A,B-2j$. None is smaller than $\Delta$.\par
If $\Delta\ge3$, apply (B.1) to the pairs $A-2i,B-2j$ with $i=j+1$ or $i=j+2$. The absolute differences satisfy $|\Delta-2|,|\Delta-4|<\Delta$, forcing all sums $A+B-2t$ for $1\le t\le2h-3$. This gives more than $h$ labels. Hence $\Delta=1$ and $P_+=\{A-m+1,\ldots,A\}$.\par
At the maximum $A$, for each $1\le v\le m-1$ exactly one of $v,2A-v$ belongs to $K$. All even $v$ in this range already belong to $K$. If an odd $v\le m-3$ is missing, apply (B.1) to $A-i,A-i-v$ for $i=(m-1-v)/2$ and for $i+1$. This requires $2A-m+1$ and $2A-m-1$. For $A\ge m+1$ the second value lies in the gap between the two admissible groups and is forbidden. For $A=m$ the second value is $m-1$, precluded by the choice of the first. Thus
\[K=\{1,\ldots,m-2\}\cup\{m-1\}
 \quad\text{or}\quad
 K=\{1,\ldots,m-2\}\cup\{2A-m+1\}. \tag{B.6}\]
At most six queens can have a label of absolute value greater than $m-1$. In (B.6) each family has at most two such labels, and B3 allows one extra occurrence per family. Hence at least $2m-6$ queens have both coordinates in $[-m+1,m-1]$. Within this interval only columns of absolute value at most $A-m$ are available, since the others are empty and $A\ge m$. One repetition gives $2m-6\le2(A-m)+2$. Write
\[A=2m-1-s,\qquad E\le s\le3.\]
\smalltitle{B9}{A finite divisibility argument}
Index the alternatives in (B.6) by $j=0,1$. Substituting the sums of squares into (B.2) gives
\[Z=\frac{m(m-1)(2m-1)}6+6s m^2-2ms(s+1)-4j(m-s)(2m-1-s).\]
For $s=0,j=1$ we have $Z=m(2m-1)(m-25)/6$, which is nonzero for even $m$. For $s=0,j=0$ the value is positive. For $s\ge1$ the minimum over $s,j$ occurs at $s=1,j=1$, since $6s m^2-2ms(s+1)$ increases and the product subtracted decreases. This minimum equals $m(m-1)(2m-1)/6-2m^2+12m-8>0$ for $m\ge18$. Thus $E=0$ is impossible.\par
For $E=1$ we require $n\mid Z$ and $1\le s\le3$. Reducing $192Z$ modulo $n=4m-1$ using $4m\equiv1$ gives the necessary condition
\[n\mid R_{sj}=3+72s-96s(s+1)+96j(1-4s)(1+2s).\]
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}\toprule
{\textbf{$s$}} & {\textbf{$j$}} & {\textbf{$R_{sj}$}} & {\textbf{$n\ge71$ and $n\equiv7\pmod8$, $n\mid R_{sj}$}} & {\textbf{$Z$ in the same order}}\\\midrule
1 & 0 & $-117$ & none & \\
1 & 1 & $-981$ & 327 & 167969\\
2 & 0 & $-429$ & 143 & 30030\\
2 & 1 & $-3789$ & 1263 & 10872746\\
3 & 0 & $-933$ & 311 & 262795\\
3 & 1 & $-8325$ & 111, 2775 & 15170, 116005175\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Divisors satisfying the condition on $n$ and values of $Z$.}\end{minipage}\par\smallskip
In every case $Z>n^2$, contradicting (B.2). This proves Theorem B+ for $m\ge18$.\par
\smalltitle{B10}{Small parameters}
For $m=4,6,\ldots,16$, B1 through B5 suffice. Enumerate all $h$-element subsets of the positive integers of each parity up to $b-E$. At each maximum choose one label $A_i\pm p$ for each remaining radius of that parity. Reject a choice only if it violates (B.1). Combine the two parity classes whenever their chosen label sets coincide. At the overall maximum $A$, choose $A\pm p$ for every radius of the opposite parity and check (B.1) for all mixed pairs. Test (B.2). The supplementary results for $m=20$ are unnecessary for the general proof.\par
\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{3pt}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{}}\toprule
{\textbf{$m$}} & {\textbf{Before (B.2), $E=0$}} & {\textbf{After (B.2)}} & {\textbf{Before (B.2), $E=1$}} & {\textbf{After (B.2)}}\\\midrule
4 & 20 & 0 & 12 & 0\\
6 & 18 & 0 & 14 & 0\\
8 & 22 & 0 & 20 & 0\\
10 & 28 & 0 & 24 & 1\\
12 & 34 & 0 & 30 & 0\\
14 & 38 & 0 & 36 & 0\\
16 & 44 & 0 & 40 & 0\\
20 & 54 & 0 & 52 & 0\\
\bottomrule\end{tabular*}\par\smallskip\tbl{Profiles before and after applying (B.2).}\end{minipage}\par\smallskip
The only profile passing (B.2) for $m=10$ has $P_+=\{8,\ldots,17\}$, $K=\{1,\ldots,9\}$ and $Z=1365=39\cdot35$. It requires a repeated coordinate $u=34$, which translates to 16 relative to the centre $b-1=18$. This line is empty. This completes the proof of Theorem B+.\par

\sectiontitle{Appendix C}{Reproducing the computations}
The program \texttt{check.py} computes Table 4. The tests in \texttt{controls.py} include covers of every bipartite graph with three vertices in each part. The program \texttt{verify\_radii.py} checks the divisor calculation and the finite cases of Appendix B. These programs run in Python 3.10 or later with assertions enabled.

Running \texttt{python3 -IB check.py} enumerates the cases for even $m$ from 6 to 28. The counter \texttt{roots} counts entries into the range test and \texttt{assignment} counts successful completions. Omitted counters are zero.

The command \texttt{python3 -IB proby.py} checks auxiliary calculations. The program \texttt{barwy\_test.py} enumerates all four-element subsets of the squares of $Q_7$ and checks the type I correspondence in Table 3. In all $13\,493$ generated geometries of this type both minority grids have the required cover. These checks complement the argument for the exhaustiveness of the cases.

\maj{II}{II. n = 4m + 1}{Board order $n=4m+1$}
In this part, references to §§2–8, equations (2)–(5) and B1–B6 refer to Part I. Parameters are local to each argument. Write $C_j$ and $R_j$ for the empty columns and rows of parity $j$.
\section{Result C. Restrictions on the colour split for \texorpdfstring{$4m+1$}{4m + 1}}

\textbf{Theorem C.} Let $m\ge3$ be an integer, $n=4m+1$ and $k=2m+1$. Suppose that \textbf{exactly $k=2m+1$ queens on distinct squares} dominate the $n\times n$ board and that the placement is nonorthodox. Thus on at least one axis there are empty lines of both parities. The smaller colour class contains $m$ or $m-1$ queens. In the latter case the following conditions hold.

\noindent 1.~No two queens share a row or a column.

\noindent 2.~The minority colour consists of squares of even coordinate sum if and only if $m$ is even.

\noindent 3.~$m\not\equiv3\pmod4$.

Consequently, for \textbf{$n\equiv13\pmod{16}$} every nonorthodox placement of this size has colour counts $m$ and $m+1$. By Kong's theorem~\cite{kong}, the conclusion holds for all such placements in this residue class when $n\ge400001$, even without assuming nonorthodoxy. This rules out a particular colour split and leaves open the existence of a placement of the prescribed size.

\textbf{Proof.} We extend the arguments of Davies, Theorem 2.3 for $4m-1$~\cite{odd} and Lemma E.1 for $4m$~\cite{grid}. Each axis has at least $2m$ empty indices. If those on one axis all have the same parity, both parities occur on the other by nonorthodoxy. The intersections of an empty line on the latter axis with the empty lines on the former require at least $m$ queens of one colour. Each colour occurs in this role.

When all four classes are nonempty, we sum the inequalities of Lemma 6 over the two product grids of the minority colour, which has $g$ queens. We obtain $2m\le2(g+1)$, hence $g\ge m-1$. For $g=m-1$ equality forces exactly $2m$ empty lines on each axis and an even cardinality for each of the four classes, as in B1. The number of queens in odd rows and the number in odd columns are both even, since each axis originally has $2m$ odd indices and each occupied line contains a single queen. The number of queens on odd squares is therefore even. Of the counts $m-1,m+2$, the even one is $m-1$ precisely when $m$ is odd.

Suppose that $m$ is odd. Equality on both mixed grids gives $|C_0|=|R_0|$, $|C_1|=|R_1|$, where the subscripts denote the parities of empty columns and rows. Hence the number of queens in even columns equals the number in even rows, and the two mixed types each have $(m-1)/2$ queens. Let $T$ be the sum of the column coordinates of the minority queens. By Lemma 6 both empty column classes have mean $T/(m-1)$. Their combined sum $2mT/(m-1)$ is even, since the number of empty odd columns is even. As $\gcd(m,m-1)=1$, we have $(m-1)\mid T$. Since $m-1$ is even, the number $(m-1)/2$ of odd summands of $T$ is also even. Thus $m\equiv1\pmod4$.

\subsection*{C1. Further restrictions on the extreme split}

Let $p\ge q$ be the sizes of the two empty column classes when $g=m-1$. The two majority grids are squares of sizes $p\times p$ and $q\times q$, since the dimensions of each minority grid sum to $2m$. Hence $p\le m+3$, and $p,q$ are even. The possibilities are $p=m+1$ or $m+3$ for odd $m$, and $p=m$ or $m+2$ for even $m$.

\textbf{When $p=m+3$}, the frame centre coincides with the board centre, and the full sets of empty coordinates on the two axes are identical and symmetric after translation to this centre. For $m\equiv1\pmod8$ the larger class of empty lines has even indices on both axes, and for $m\equiv5\pmod8$ it has odd indices.

To prove this, apply Lemma 6 to both minority grids and the larger majority square. On each axis the two empty classes and the queens of each colour separately have the same mean. Since there are no repeated coordinates, this mean is the board centre $2m$. Davies's Lemma C.1 applied to the larger square shows that the larger empty classes coincide and are symmetric, and that the two sets of majority labels coincide and are symmetric in the translated coordinates.

The reflection argument in B2 also works for any two positive \textbf{even} dimensions $a,b$ with sum $2g+2$ when the axis of size $a$ is symmetric. Indeed, we replace the exponent $g+2$ by $a-1$. For $r=1$ the coefficient $f_{a-1}$ has absolute value $\binom{g-1}{(a-2)/2}>0$. For $r\ge2$ we need at least one nonzero coefficient with odd index in $[a-1-r,a-1]\cap[0,2g-r]$. Before truncation the interval contains at least two such indices, so the recurrence in B2 applies. Truncation on the left leaves $f_1=r$, and truncation on the right leaves one of $f_{2g-r},f_{2g-r-1}$ with absolute value 1 or $r$, respectively, according to parity.

Applying this reflection to the minority rectangles along the two axes gives $D=S=-S$ for the minority as well. Coverage is preserved under transposition and reflections. We may therefore replace the smaller factor of one grid by the union of both smaller classes and their reflections. An increase of even one in cardinality would violate the perimeter bound. Thus the smaller sets also coincide and are symmetric. Each colour has distinct labels within each family, since the perimeters of the larger square and the minority rectangles require all available hits.

Let $o$ be the number of odd empty lines on one axis. Since the two label families coincide, the sum of squares of the labels in one family equals the sum of squares of all queen coordinates. Modulo eight this gives $m-1\equiv2(2m-o)$ by symmetry and the absence of repeated coordinates. Substituting $o=m\pm3$ proves the assertion.

\section{Odd boards of order \texorpdfstring{$n\equiv1\pmod 8$}{n congruent to 1 (mod 8)} with \texorpdfstring{$n\ge17$}{n >= 17}}

We use Davies's Lemma 6 from his paper on even boards~\cite{grid} and the parts of the proof for orders congruent to 7 modulo 8 that concern full grids. Section numbers here refer to that proof.

\textbf{Claim.} Let $m\ge4$ be even. In any nonorthodox placement of exactly $2m+1$ queens on distinct squares that dominates $Q_{4m+1}$ in the ordinary sense, the two colour classes have sizes $m$ and $m+1$.

\subsection*{Two full grids}

Suppose that the minority has $g\le m-1$ queens. Each axis has at least $2m$ empty lines. If the empty indices on one axis all have the same parity, both parities occur on the other by nonorthodoxy. On one such line the minority must hit at least $2m$ targets, which is impossible. Hence all four classes are nonempty. Summing Davies's Lemma 6 over both minority grids gives $2m\le 2(g+1)\le2m$. In particular $g=m-1$, each axis has $2m$ empty indices and both classes on each axis have even cardinality. No row or column is repeated.

With indices starting at zero, each axis has an even number of occupied odd indices, so an even number of queens have odd coordinate sum. Thus the minority queens have even coordinate sum. The two equalities give minority grid sizes $p\times q$ and $q\times p$, where $p+q=2m$, $p\ge q$. The majority has $m+2$ queens and covers the grids $p\times p,\ q\times q$. Hence $p\le m+3$ and $p=m$ or $m+2$.

On each axis translate the origin to the minority mean, which is also the mean of each class of empty lines. For $m\ge6$ we apply §2 to \textbf{two full} grids, without adjoining roots. This requires only odd $g=m-1$, dimensions $m,m$ or $m-2,m+2$, zero means and coverage. We obtain symmetry of both classes on each axis and a common set of minority labels in the two families $D,S$ of the form $\{0\}\cup(\pm L)$, where $L$ consists of $h-1$ distinct positive even integers and $h=m/2$. Distances from the new origins are integral because the extremes of each class have the same parity. The two origins have the same parity because zero is a label. The labels are distinct by saturation of the perimeter.

For $m=4$, $g=3$ and a $4\times4$ square, weight 2 in §2 gives $F_2=G_2$, and the weight 3 equations for $i=1,3$ have nonproportional vectors $(A_1,A_3)=(3,1)$ and $(B_2,B_0)=(-3,1)$. We apply them also after transposition. For the $2\times6$ and $6\times2$ rectangles put the smaller axis first by transposing the second rectangle. At weight 2 the indices $i=1,j=3$ give $F_2=G_2$. At weight 3 the indices $i=1,j=2$ give $F_3-G_3=0$, since $A_1=3$ and $U_3=0$. The second rectangle gives $-F_3-G_3=0$ because the differences change sign. The coefficients of weights 3 and 5 on the larger axis vanish on placing that axis first and taking $i=3,1$, respectively, with $j=0$. This completes the symmetry argument.

Let $w$ count minority queens with both coordinates originally odd. The total number of occupied odd lines on the two axes is $2m=2w+m+2$, so $w=h-1$. After translation the two coordinate parities on each axis occur among the minority queens $h-1$ and $h$ times in some order. On each axis an even number of minority coordinates are odd, since their sum is zero.

\subsection*{Arithmetic progressions}

The full symmetric classes have even sizes, so zero is absent from the empty indices. For the two squares use (2) of §3 and B6, and for the two rectangles use (3) and the lemma of §4. The larger maxima have opposite parities, since the two origins agree modulo two. Hence for $h\ge4$ we have $L=\{d,2d,\ldots,(h-1)d\}$, where $d$ is positive and even. For $h=2,3$ the finite check allows arbitrary $L$.

Now let $m\ge26$. Choose the $p\times p$ majority grid and put $r=p/2$. If $4\mid d$, both coordinates of every minority queen would be even. For $d\ge10$ each axis would have to accommodate $m-1$ distinct multiples of $d/2$, more than $\lceil (4m+1)/5\rceil$. For $d=6$ all minority coordinates are multiples of three. On each of the chosen grid axes, all empty indices in that class have the same residue up to sign modulo three by (2) or (3). This residue cannot be zero since $p+m-1>\lceil n/3\rceil$. Thus each nonzero residue has $r$ indices. Adding the four perimeter bounds as in §5 gives the following bounds on the number of majority labels divisible by three.
\[2m-12\le 4(2r-2)-2(m+2)\le f_0+g_0\le m+2+\lceil n/3\rceil-(m-1)=\lceil n/3\rceil+3.\]
Only a queen with both coordinates divisible by three can be counted twice. The inequalities are incompatible for $m\ge26$. This leaves $d=2$.

Consequently the radii of the two axes of the chosen grid are $A-2i,B-2j$, $0\le i,j<r$, where $A>B$ after transposition if necessary. This follows from (2) and (3) and the exclusion of zero and repetitions. The minority coordinates lie in $[-m+2,m-2]$. We have $B\ge2r-1>m-2$, and on the axis corresponding to $B$ the minority needs at least $h-1$ distinct indices of the parity of $B$. At most $B-2r+1$ such indices are available. Hence $B\ge2r+h-2\ge3r-3$.

\subsection*{Concentration and contradiction}

In the notation of §6 we have $J=0$ and
\[E=2(m+2)-4r=\begin{cases}4&p=m,\\0&p=m+2.\end{cases}\]
Each term $u_{zj}-t_{zj}$ is nonnegative by (4), where the second index denotes parity. Omitting the label $k=0$ costs at least $\lfloor r/2\rfloor-1\ge5>E$. For $\Delta=A-B\ge3$, omitting the label $k=-1$ in any sign pair costs at least $r-1-\lfloor r/2\rfloor>E$, so we need four additional labels. Only $E=4$ remains possible. For $\Delta\ge5$ omitting the label $k=-2$ would cost at least a further $r-3-\lceil r/2\rceil>0$, so all four further labels would be needed, which is also impossible. Hence $\Delta=1$ or $(\Delta,E)=(3,4)$.

By the final calculation in §6 with $c=2(\Delta-1)$, at most $2E+4-2c$ occurrences remain after the selected labels are set aside. For $p=m,\Delta=1$ there are at most $a=12$ such occurrences and the labels set aside have absolute value $\le w=m-1$. In the other cases $a=4,w=m+1$. Removing queens with labels that were not set aside leaves at least $v=2m+1-a$ queens with no repeated coordinate on either axis. By §7 with $F(t)=t^3-t$,
\[4F(v)\le8F(m-1)+8F(w+1).\]
For $u=(m-26)/2$ the coefficients of the left side minus the right side in the basis $1,u,\binom u2,\binom u3$ are $(10320,21360,6720,768)$ and $(170208,52080,9408,768)$, respectively. This gives a contradiction.

\subsection*{Finite check}

For $m=4,6,\ldots,24$ the computation adapts §8. It uses (2),(3), all maxima from 1 to $2m$ and labels of absolute value up to $4m$. These bounds suffice by the presence of both signs on a board of span $4m$ and saturation of the perimeter. The two full grids give $X,Y$ without deletions. The procedure checks the available minority coordinate counts of both parities and the possibility of pairing each minority label. In the majority graph it rejects matchings larger than $2m+4$, then enumerates inclusion-minimal vertex covers with a limit of $m+2$ per family. After setting aside $D_0,S_0$, it applies the moment inequality with $v=2m+1-r-s$, where $r=m+2-|D_0|$ and $s=m+2-|S_0|$.

For each board position containing the empty lines and preserving the parity agreement of the origins, let $U,V$ be the sets of actually occupied coordinates and let $P$ denote the sum of squares of the elements of a set. The remaining labels must have sums $\sum V-\sum U-\sum D_0$ and $\sum V+\sum U-\sum S_0$ and combined sum of squares
\[2P(U)+2P(V)-4P(L)-P(D_0)-P(S_0).\]
We enumerate all such multisets of labels attainable from $U\times V$, allowing multiplicities. In the complete majority lists each difference $d$ requires a sum $s$ with $(s-d)/2\in U,(s+d)/2\in V$, and each sum requires such a difference. This necessary condition alone eliminates all candidates.

The computation gives 3,790 oriented profiles, 3,828 minimal covers, 22 pairs of a cover and a board position consistent with the moments, and 36 completions. None passes the partner test. These counts refer to stages of the search and may include symmetry-related repetitions.

\section{The case \texorpdfstring{$m\equiv1\pmod4$}{m congruent to 1 (mod 4)}, \texorpdfstring{$p=m+1$}{p = m + 1}}

On $Q_{4m+1}$ with $m\ge5$, suppose that a nonorthodox dominating placement of exactly $2m+1$ queens has colour counts $m-1$ and $m+2$. By Theorem C, each occupied line contains one queen, and the minority lies on odd squares, with $(m-1)/2$ queens of each mixed type. Put $g=m-1=2h$. The two rectangular minority grids have sizes $(g+2)\times g$ and $g\times(g+2)$. Classes of the same size have indices of the same parity before translation. On each axis take the origin at the mean minority coordinate, which is the common mean of the two empty classes by Davies's Lemma 6.

\subsection*{Symmetry}

A short proof follows directly from Davies, Lemma C.2~\cite{grid}. Apply the lemma to the first grid and the transpose of the second. It gives the reflections of both long classes and the identities $D=S$ and $-D=S$ after translation. Thus we can adjoin the reflection of each short class without affecting coverage. Even one new coordinate would violate the perimeter bound. Both short classes are therefore symmetric as well. The form of the progression in the next section also follows from Davies's Lemma C.4. Both lemmas are earlier results. We give an additional argument based on the coefficient comparison for the class 7 modulo 8.

Adapt the induction of §2 for that class. All grids are full. In the coefficient formula replace $+U_r B_j$ by $-U_r B_j$, since $B_{2g-j}=B_j$ for even $g$. For even $r\le g$ it suffices to show that $A_i$ is nonzero for some odd $i$ in $[g+2-r,g+1]$ truncated to $[0,2g-r]$. For $r=2$ use the formula of §2. For $r\ge4$ there are at least two consecutive odd indices, so Davies's Lemma 10(2) applies, except when $g=r=4$, where $i=3$ gives $A_i=4$. For odd $r$ take width $g+2$ on the first grid and then width $g+2$ on the transpose of the second. For $r=3$ the difference of the ratios of §2 at $u=(g+2)/2$ suffices, since $g-2u=-2$. For $5\le r\le g-1$ there are at least three consecutive odd indices, so Lemma 10(3) applies. Transposition changes the sign of the difference labels. Both combinations $F_r-G_r$ and $F_r+G_r$ vanish, as do the coefficients of both longer axes. Substitution in the equations with even $i$ gives vanishing on the shorter axes. For $r=g+1$ only the longer axis remains, and $i=1,j=g-2$ suffices. Even weights greater than $g$ present no difficulty.

All axis classes are symmetric after translation, the origins are integral, and the two minority label families coincide and are symmetric. The perimeter requires $4g$ hits, ruling out repetitions. Hence zero does not occur since $g$ is even. Write the families as $\pm L$ for $h$ positive radii. Each axis class has even cardinality, so it contains no zero.

\subsection*{Rigidity of the rectangle}

Let $A,B$ be the maxima on the long and short axes of the grid under consideration. For $B\ge A$ we would need $h+1$ distinct positive labels, since the pairs $B\pm x$ are mutually disjoint and zero is unavailable. Thus $A>B$. The short axis is $\pm(A-L)$ with no repetitions, so $A-B\le l\le A+B$ for $l\in L$ and $2A\notin L+L$. The long axis admits $\pm(B-l)$ and also $\pm(B+l)$ only for $l=A-B$. All are needed to obtain $h+1$ radii, so $d=\min L=A-B$ and the long axis is $\pm(\{A\}\cup(B-L))$. Hence $2B\notin L+L$ and $A+B\notin L$, since otherwise $B-(A+B)=-A$ repeats a coordinate. For $t\in L$ the pair $A-2d=B-d,A-t$ admits $|2d-t|$ or $|2B-t|$ as a positive label. The second possibility is excluded by $2B\notin L+L$ or $t-2B<d$. Thus $|2d-t|\in L$. We cannot have $d<t\le2d$, and descent gives $L=\{d,3d,\ldots,(g-1)d\}$.

The minority coordinates are multiples of $d$, and both parities occur on each axis, so $d$ is odd. The minority labels retain their parity, the two axis origins have the same parity, and the maxima $A$ of the two rectangles have the same parity. Each $A\le2m$, since $\pm A$ lie on the board.

\subsection*{Large $m$}

For $m\ge41$ the capacity bound $g>\lceil(4m+1)/5\rceil$ excludes $d\ge5$. For $d=3$ both large axis sets have $r=(m+1)/2$ coordinates in each nonzero residue class modulo three. Otherwise the empty coordinates of the class and the minority alone would require $2m$ positions divisible by three. Add the four perimeter bounds for the grid of large axes covered by the majority. Each of the four $r\times r$ subgrids requires $2r-2$ labels. Labels of residue zero in each family are counted twice and the others once, so $f_0+g_0\ge4(2r-2)-2(m+2)=2m-8$. At the same time $f_0+g_0\le m+2+\lceil(4m+1)/3\rceil-(m-1)$, since two labels divisible by three require both coordinates to be divisible by three. This is a contradiction.

For $d=1$ the longer axis has radii $A,A-2,\ldots,A-g$, and the shorter one has $A-1,A-3,\ldots,A-g+1$. The entries of both lists are positive since the longer axis admits neither zero nor a pair of opposite values in the list of radii. These lists belong to different axes of a single rectangle. We therefore use only the longer axis to bound $A$. The minority coordinates have absolute value at most $g-1$. There are $h$ minority coordinates of the parity of $A$ on this axis, and all indices of this parity from $A-g$ to $A$ are empty, as are their negatives. Hence $h\le A-g-1$ and $A\ge3h+1=3r-2$.

Now take the large axes of the two rectangles. Let $A\ge B$ be their maxima, with $\Delta=A-B$ even. The majority covers their product. Use the notation of §6 with $\alpha_k=\Delta+2k$, $\beta_s=A+B-2s$. We have $\beta_{2r-2}-\alpha_{r-1}=2B-6r+6\ge2$, so the lists are disjoint. There are no deletions. For each of the four sign patterns and each parity of $k$, let $t$ count the missing first labels and $u$ count the distinct occupied second labels with $s$ of that parity. When $t>0$ and $k$ is the first missing index, $u\ge r-k$, $t\le\lceil(r-k)/2\rceil$. Thus $u-t\ge0$. When $\Delta=0$, the only collisions in the first lists are the double counting of each of the two zeros. Hence the sum of $u-t$ plus the number of additional distinct labels outside the lists is at most $E=2(m+2)-4r+2[\Delta=0]\le4$. Omitting $k=0$ would give $u-t\ge\lfloor r/2\rfloor>4$, so both zeros are indeed occupied when $\Delta=0$.

For $\Delta\ge4$ all four additional labels of absolute value $\Delta-2$ are necessary. Otherwise $k=-1$ forces $r-1$ labels from the second list with $t\le\lfloor r/2\rfloor$, exceeding $E=2$. Four additional labels also exceed $E$, so $\Delta\le2$. In each sign pair $u\ge2t$ for the parity opposite to that of $r-1$, and $u\ge2t-1$ for the other. Summing gives $M=\sum t\le E+4$. Set aside one occurrence of each occupied first label, avoiding double counting of the zeros. This leaves $E+M\le12$ occurrences. Every label set aside is even and has absolute value at most $m+1$.

Removing queens with majority labels that were not set aside leaves at least $2m-11$ queens with no repeated coordinate on either axis. For $F(v)=v^3-v$, the calculation in §7 gives
\[4F(2m-11)\le8F(m-1)+8F(m+2).\]
The difference of the two sides in the basis $\binom{m-41}{j}$, $j=0,\ldots,3$, has coefficients $283968,\allowbreak39648,\allowbreak2928,\allowbreak96$. This contradiction settles the case $m\ge41$.

\subsection*{Small $m$}

The finite check uses the moment calculation for the class 7 modulo 8 and covers $m=5,9,\ldots,37$. It considers all odd $d$ satisfying $(m-2)d\le4m$ and the two maxima $A$ of the same parity, subject to the bounds on the radii above. It pairs the short axis of one grid with the long axis of the other and conversely. For all majority targets it generates minimal covers by differences and sums, then the axis origins, first and second moments, and missing labels of both families with multiplicities. In 43 cases it reaches the multiset completion step. For 59 completions it attempts an exact assignment of the chosen label lists to the axes, branching on the shortest list of possibilities for a required coordinate or label. No placement survives.

\section{Two grids whose dimensions differ by six}

In this section $m=2h+1\equiv1\bmod 4$, with $h\ge2$ even. We consider ordinary domination of a board of order $n=4m+1=8h+5$ by exactly $2m+1$ queens on distinct squares. The placement is nonorthodox. We assume that $2h$ queens occupy squares of odd coordinate sum and $2h+3$ occupy squares of even coordinate sum. The case $p=m+3=2h+4$ of C1 leads to a contradiction.

\subsection*{Reduction from C1}

Each axis has $2m$ empty lines, and every remaining line contains one queen. The larger class of empty lines has the same parity on both axes. Both minority grids $p\times q,q\times p$, $q=2h-2$, and the larger majority square $p\times p$ attain equality in Davies's Lemma 6~\cite{grid}. On each axis the means of the individual empty line classes and the means of the two queen colours all coincide. Since there are no repeated coordinates, their common value is the board centre. Take it as zero. The square gives equal symmetric large classes and identical symmetric families of majority diagonals by Davies's Lemma C.1. The reflection argument in C1 applied to both rectangles gives the same conclusion for the minority labels. By reflection and transposition we may take the union of both small classes and their reflections on the smaller axis. An increase in size would violate the perimeter inequality. Thus the small classes are also equal and symmetric. Each of the three perimeters requires all available hits, and no diagonal family has repetitions.

Let $X,Y$ denote the \textbf{positive radii} of the large and small classes, of sizes $h+2,h-1$. Each class has even cardinality, so it contains no zero. Both minority families are $\pm L$, where $L$ consists of $h$ positive odd integers. Both majority families are $\{0\}\cup(\pm T)$ with $h+1$ positive even integers in $T$. Every pair $(x,y)$ of radii in the rectangle requires $|x-y|\in L$ or $x+y\in L$. We may choose either sign for each radius.

\subsection*{The two smallest labels}

Let $A=\max X$, $B=\max Y$. We must have $A>B$, since $B>A$ would require $h+2$ labels from the disjoint pairs $B\pm x$. Parity rules out equality. Put $d=A-B$. On the side indexed by $A$ we must choose one label $A\pm y$ for each of the $h-1$ distinct radii $y$. On the side indexed by $B$, the radii of $X$ are among the values $|B-t|$ for $t\in L$ or $B+t$ for $t\in L$ with $t\le d$. To obtain $h+2$ radii we need at least two labels $\le d$. Of the $h-1$ chosen labels, only $A-B$ can satisfy this inequality. Thus there is exactly one smaller label $e<d$, and $d$ is the second smallest. We obtain
\[X=\{B+d,B+e\}\cup\{|B-t|:t\in L\},\qquad
Y=\{|A-t|:t\in L\setminus\{e\}\}.\]
All radii in each expression are distinct and positive. Hence $2B\notin L+L$, $2B+e,2B+d\notin L$ and $\max L<2B+d$. For every $t\in L$ we have $|2B-t|\notin L$. For $t\le2B$ this follows from the excluded sum, and for $t>2B$ the only possible value below $d$ would be $e$.

For $t\ne e$ in $L$, the pair $B-d,A-t$ forces
\[|2d-t|\in L. \tag{1}\]
By descent, $L$ consists of initial segments of the three sequences $d,3d,5d,\ldots$, $e,2d+e,4d+e,\ldots$ and $2d-e,4d-e,\ldots$. Indeed, only $e$ lies below $d$, and between $d$ and $2d$ the only possibility is $2d-e$.

\subsection*{An identity for all parameters}

Let $P$ be the set of positive occupied radii, and put $S(U)=\sum_{u\in U}u^2$. Each occupied line contains one queen. The two axes have identical symmetric sets of occupied coordinates. Each family of labels contains exactly one occurrence of zero and one of each sign of every element of $L\cup T$. Summing $(y-x)^2+(y+x)^2=2(x^2+y^2)$ over the queens gives
\[2S(P)=S(L)+S(T).\]
\subsection*{The case $Q_{21}$, with $h=2$}

Here $|X|=4$, $Y=\{B\}$, $L=\{e,d\}$ and $|T|=3$. Every positive radius belongs to one of the sets $X,Y,P$ and is at most 10. If $X$ consisted of even integers, $P$ would contain four odd integers. Then $2S(P)\equiv0\pmod4$, whereas $S(L)+S(T)\equiv2\pmod4$. Thus $X$ consists of four of the integers $1,3,5,7,9$. We have $d\ge3$, $A\le9$ and $B=A-d\in\{2,4,6\}$.

Let $u$ be the unique odd radius among $1,3,5,7,9$ outside $X$. The side indexed by $B$ gives $X=\{B+e,B+d,|B-e|,|B-d|\}$. Thus $S(X)=4B^2+2S(L)=165-u^2$. Substituting $S(P)=385-B^2-S(X)$ in the second-moment identity gives
\[S(T)=770-\frac52 S(X)=770-\frac52(165-u^2)=\frac{715+5u^2}{2}.\]
Since $u$ is positive and odd, $5\mid S(T)$ and $S(T)\ge360$.

Each of the six unordered pairs of distinct $x,y\in X$ requires a label $|x-y|$ or $x+y$ in $T$. The three pairs containing $A$ have disjoint sets of possible labels. Thus all three labels must be used, and the largest cannot exceed $9+7=16$. The squares of integers not divisible by five have residues $\pm1$ modulo five. Three such residues cannot sum to zero modulo five. Hence 10 must occur among these positive even labels bounded by 16. At least one other label is at least 14, since $12^2+10^2+8^2=308<360$.

A label of 14 or 16 covers at most one pair, respectively $\{5,9\}$ or $\{7,9\}$. The label 10 covers at most two pairs, $\{1,9\}$ and $\{3,7\}$. Any fixed label $t$ covers at most three pairs, since for a given larger element $x$ the smaller must be $|x-t|$, and there are only three possible larger elements. To cover six pairs, the label 10 must therefore cover both of its pairs. Then $X=\{1,3,7,9\}$ and the large label is 16. The last label would have to cover both $\{1,3\}$ and $\{1,7\}$. It would have to belong to the disjoint sets $\{2,4\}$ and $\{6,8\}$. This contradiction settles $Q_{21}$ without computational enumeration.

\subsection*{The ratio of the two smallest labels for $h\ge4$}

For $h\ge4$ we prove that $d=3e$. If $2d-e\in L$, the pair $B-e,A-(2d-e)$ forces $|d-2e|\in L$ since $|2B-d|\notin L$. This gives $|d-2e|=e$. If $2d+e\in L$, the pair $B+e,A-(2d+e)$ similarly forces $d+2e\in L$, and (1) reduces this to the same equation. If both labels are absent, $3d\in L$ and $B>d$. The two pairs $B\pm e,A-3d$ then require $|2B-2d\pm e|\in L$. Both expressions inside the absolute values must be positive, since a negative value would have absolute value less than $e$. Two elements at distance $2e$ in a set consisting of $e$ and odd multiples of $d$ are possible only when $d=3e$.

\subsection*{Absence of gaps}

We claim that $L=\{e,3e,\ldots,(2h-1)e\}$. Otherwise let $v\ge5e$ be the first missing odd multiple of $e$ below the maximum. For $t\in L$ above $v$ use the pairs $B\pm e,A-t$. They require, respectively,
\[t-2e\in L\ \text{or}\ |2B-(t-4e)|\in L,\qquad
t-4e\in L\ \text{or}\ |2B-(t-2e)|\in L .\]
Thus $v+2e$ is impossible since $v-2e\in L$. Descent by $6e$ in (1) leaves only the sequence $v+4e,v+10e,\ldots$ above $v$, necessarily including its first term. Substituting $t=v+4e$ gives $a=2B-v-2e$ and $a+2e$ in $L$. Indeed $v+4e<2B+3e$, so $a>-e$ and a negative value is impossible. Both elements must lie below $v$, since the gaps above it are at least $6e$. If $a=e$, then $v+4e=2B+e$, which has been excluded. If $a>e$, we have $a-2e\in L$ and $(a-2e)+(v+4e)=2B$, again a contradiction.

\subsection*{The common difference and the second moment}

Thus $X$ consists of the absolute values of $A-2ie$ for $0\le i\le h+1$, and $Y$ of the absolute values of $A-(3+2j)e$ for $0\le j\le h-2$. Since $(2h-1)e<2A-3e$, we have $(h+1)e<A\le4h+2$, so $e=1$ or $3$.

If $e=3$ and $3\mid A$, all empty lines belong to a single residue class modulo three, which has insufficient capacity. If $3\nmid A$, each $1\le i\le h+1$ requires one member of the pair $6i, |2A-6i|$ in $T$, by considering $A,A-6i$. The pairs are disjoint and positive, so they exhaust the available labels. For $i\le h$ the pair $A-6j,A-6(j+i)$ with $j=h+1-i$ forces $6i$, since the alternative $|2A-6(2h+2-i)|$ belongs to none of the pairs by $3\nmid A$. Each majority family has at most two labels not divisible by three. Hence at least $2h+3-4$ majority queens and $2h$ minority queens have both coordinates divisible by three. For $h\ge4$ the number $4h-1$ exceeds $\lceil(8h+5)/3\rceil$.

This leaves $e=1$. Distinctness of the positive radii in $X$ forces $A>2h+2$, since otherwise two opposite signs would give the same radius or zero would occur. The empty radii of all classes form the interval $[A-2h-2,A]$ with the two radii $A-1$ and $A-(2h+1)$ omitted. The minority coordinates have absolute value at most $2h-1$. The radius $A-1$ is outside this range, and the other gap provides at most two indices. We therefore require $2(A-2h-2)-1+2\ge2h$ available indices on the axis, so $A\ge3h+2$.

For $i=1,\ldots,h+1$ one label in $T$ must be chosen from each pair $2i,2A-2i$. The pairs are disjoint. For $i\le h$ use the pair with $j=h+1-i$ again. The alternative is $2A-2(2h+2-i)$, smaller than $2A-2(h+1)$ and larger than $2h+2$ except when $A=3h+2,i=1$. In this one case take $j=h-1$ in place of $h$. The alternative is then $2h+6$, strictly between $2h+2$ and $4h+2$ for $h\ge4$. Hence $2i$ is necessary. Only the last label can be large.

For $e=1$, increasing $A$ shifts all positive empty radii away from the centre by the same amount, preserving their number. Hence the sum $S(P)$ is smallest at the limiting value $A=4h+2$. The occupied radii are then 1 to $2h-1$, together with $2h+1$ and $4h+1$. The right side of the second-moment identity is at most the sum of squares from 1 to $2h$ plus the square of $6h+2$, since the last label is at most $2A-2(h+1)$. Retaining the term $(2h+1)^2$ in the lower bound gives
\[\begin{aligned}
2S(P)-S(L)-S(T)&\ge
2\left(\sum_{i=1}^{2h-1} i^2+(2h+1)^2+(4h+1)^2\right)
-\sum_{i=1}^{2h}i^2-(6h+2)^2\\
&=\sum_{i=1}^{2h-1}i^2=\frac{h(2h-1)(4h-1)}{3}>0 .
\end{aligned}\]
This contradicts the identity. Already at $h=4$ on $Q_{37}$ the lower bound on the left side is 1020 and the upper bound on the right is 880, giving a gap of 140.

\textbf{Scope.} Throughout the branch $p=m+3$ the proof following the reduction in C1 is analytic. A supplementary check reproduces the cases $Q_{21}$ and $Q_{37}$ without assuming the progression. It gives 28 and 22 sets before the moment comparison, respectively, and zero afterwards. The proof does not depend on this check. For $p=m+1$ the separate argument for the shorter rectangle includes its own finite check.

\maj{III}{III. n = 8h + 3}{Board order $n=8h+3$}
\lead{start8}{Reduction to six types}
Let $h\ge2$, $g=2h$, $n=4g+3$, $k=2g+2$. Suppose a nonorthodox dominating placement is unbalanced, so $s\le g$. If the empty lines on one axis all have the same parity, both parities occur on the other axis. On a single line at least $2g+1$ minority targets must then be covered, although the minority diagonals can hit at most $2g$ of them.

This leaves four nonempty classes. Round each cardinality up to an even integer. The sum over both axes is at least $4g+4$ and, by Lemma 6 of Davies applied to both minority grids, at most $4s+4$. Thus $s=g$. Both grids attain equality and each axis has $2g+2$ indices after rounding. Hence the dimensions of the two rectangles are transposes of each other. The majority grids bound the larger dimension by $g+3$. Since $g$ is even, the only possible dimensions are $g+2$ and $g$.

An axis has $2g+1$ or $2g+2$ empty indices. In the latter case one occupied line is repeated and both empty classes are full. In the former, either the short class or the long class is shorter by one, and no occupied line is repeated. This gives nine ordered pairs, or six up to transposition. Write $H,C$ for the long and short column classes and $T,R$ for the long and short row classes. Rounding the dimensions does not assume coverage of additional points.

\section{The second reflection for shortened rectangles}

This argument covers all six types of grid pairs for $g=2h\ge4$. It uses Lemma 6 of Davies and gives the calculation needed for Lemma 10(3), as in §§1–2 of the proof for boards of order 7 modulo 8. We also give the weight-six calculation below.

\textbf{Theorem.} Suppose the diagonals of $g$ queens cover $H\times R$ and $C\times T$. On each axis the longer class ($H$ or $T$) has $g+2$ or $g+1$ elements and the shorter class ($C$ or $R$) has $g$ or $g-1$. At most one class on each axis is shortened. The two classes on each axis consist of integer indices of opposite parities. After translation to the mean coordinates of these queens, both families of covering labels coincide with a single set $L=-L$ of cardinality $g$, and both means are integers. Every full coordinate class is symmetric. Each shortened class can be enlarged by adjoining its reflection while preserving coverage. A shortened class containing zero is already symmetric and retains odd cardinality.

\subsection*{1. Interpolation equations}

By Lemma 6, the mean of each full class equals the mean of the corresponding queen coordinates. We work in these translated coordinates. Let $F,G$ be the monic polynomials with roots given by the labels $y-x,y+x$, counted with multiplicity. Thus $F_1=G_1=0$. A subscript gives the distance from the leading coefficient. Transposition replaces $F_i$ by $(-1)^i F_i$. For a coordinate set $X$ put
\[E_X(z)=\prod_{x\in X}(1-xz),\quad H_X(z)=1/E_X(z),\quad h_a(X)=[z^a]H_X(z).\]
For $P(x,y)=\sum p_{ij}x^iy^j$ and non-negative $i,j$ write
\[W_{ij}(X,Y)=\sum_{a,b\ge0} h_a(X)h_b(Y)p_{i+a,j+b}.\]
If $P$ vanishes on $X\times Y$, then $W_{ij}=0$ for $i<|X|,j<|Y|$. Indeed, sum the values of $x^{|X|-1-i}y^{|Y|-1-j}P(x,y)$ at the grid points, weighting each by the reciprocal of the product of the derivatives of the two coordinate polynomials at that point. In one variable the weighted sum of powers of degree $|X|-1+a$ is $h_a(X)$ for $a\ge0$ and zero for lower non-negative degrees, by partial fractions or Lagrange interpolation.

For a shortened axis we may form the formal completion $Y^*$ by adjoining $v=-\sum Y$, even if this produces a repeated root. Then $W_{ij}(X,Y^*)-vW_{i,j+1}(X,Y^*)=W_{ij}(X,Y)$. This completion does not imply coverage of any extra squares.

\subsection*{2. The first reflection}

For $P=F(y-x)G(y+x)$ put
\[B_i=[z^i](1-z^2)^g,\qquad A(i,r)=[z^i](1-z)^{g-r}(1+z)^g.\]
Define the weight by $r=2g-i-j$. For centred axes, the contribution to $W_{ij}$ of the new coefficients of the label polynomials and the monic axis polynomials $U,V$ is
\[A(i,r)(F_r+(-1)^iG_r)-B_{i+r}U_r-B_iV_r.\]
We can verify the condition on the means in Lemma 6 directly. For any covered grid $X\times Y$ with non-empty coordinate sets, let $p,q$ be their cardinalities rounded up to even integers. If $p+q\ge2g+4$, there exist non-negative even indices $i\le p-2,j\le q-2$ with sum $2g$. This gives the contradiction $0=W_{ij}=B_i\ne0$. When $p+q=2g+2$ and $|X|=p$, put $i=p-1,j=q-2$. Since $F_1=G_1=0$ and $B_i=0$, we have $0=W_{ij}=B_p\sum X$, whence $\sum X=0$. Transposition gives the corresponding result for the other axis.

In the coefficient formula for $r>g$ we omit the first term. In particular, when $i$ is odd there is no term in $V_r$. Weights 0 and 1 vanish in the rectangle of full degrees by parity and the condition on the means.

Suppose the first axis has a full class of size $p\in\{g,g+2\}$ and the second a full or shortened class. For $r\le g$ we may use all odd $i$ in $[p-r,p-1]\cap[0,2g-r]$. When the second axis is shortened we use its actual series $H_Y$. In the induction on odd powers of $x$, the lower terms vanish if at earlier weights $F_s=G_s$ and $U_s=0$ for odd $s$, with $F_s=G_s$ also at even weights. This follows from evenness in $x$ of the known parts of the product and of the series $H_X$.

For $r=2$ we have $A(p-1,2)=2(-1)^{(p-2)/2}\binom{g-2}{(p-2)/2}\ne0$. For even $4\le r\le g$ the coefficients at two consecutive odd indices cannot both vanish, by the recurrence
\[(i+1)A(i+1,r)=rA(i,r)-(2g-r-i+1)A(i-1,r).\]
For even $4\le r\le g$ the stated interval contains at least two such indices except when $(g,p,r)=(4,6,4)$, where $A(3,4)=4$ suffices. For odd $5\le r\le g-1$, three consecutive odd indices give the linear independence of $A(i,r),B_{i+r}$ by Lemma 10(3) of Davies. When $p=g+2,r=g+1$ only $U_r$ remains, and $i=1,j=g-2$ suffices.

To verify the independence, put $m=2g-r$, $A_i=A(i,r)$ and let $i$ be the middle of the three indices. Eliminating the even indices from the recurrence gives
\[(i+1)(i+2)A_{i+2}=
 [r^2-(m-i)(i+1)-i(m-i+1)]A_i-(m-i+1)(m-i+2)A_{i-2}.\]
The three values of $A$ cannot vanish simultaneously. If they were proportional to the corresponding values of $B$, division by $A_i$ would give the ratios $-(m-i)/(i+r+2)$ and $-(i+r)/(m-i+2)$ at the two ends. Substituting and cancelling $r$ gives $m-i+1+r=(i+1)(m-i)/(i+r+2)$, a contradiction.

For $r=3$ and $i=2v-3$ we have
\[\frac{A(i,3)}{B_{i+3}}=\frac{v(v-1)(3g+2-4v)}{g(g-1)(g-2)}.\]
The forward difference of this ratio is $6v(g-2v)/(g(g-1)(g-2))$. For $p=g+2$ this gives $F_3=G_3,U_3=0$ and hence the whole induction. \textbf{Every full long class yields the corresponding reflection.} For $p=g$ both ratios equal $u=(g+2)/(4(g-1))$. We obtain only $U_3=u(F_3-G_3)$. If we already know that $F_3=G_3$, the induction continues.

\textbf{Application of an earlier result.} Suppose both long classes are shortened. For even $g\ge6$ the first reflection follows from Lemma M.2 of Davies and the observation following its proof, pp. 82–83~\cite{grid}. Choose $T_0\subset T$ and $H_0\subset H$, each with $g$ elements. In $C\times T_0$ the first axis and both label families $D,S$ have sum zero. The lemma imposes no such condition on the second axis. For the sums of cubes we have $p_3(D)^2=p_3(S)^2$. If $p_3(D)=p_3(S)$, the lemma gives $C=-C$ and $D=S$. Otherwise $p_3(-D)=p_3(S)$, so we apply the lemma to $R\times H_0$ after transposition, with label families $-D,S$. This yields the first reflection in that orientation. The reflection applies to the whole short axis and to the label families, regardless of the choice of subsets. Since the roots sum to zero, Newton's identities give $p_3(D)=-3F_3$ and $p_3(S)=-3G_3$.

\textbf{Calculation including $g=4$.} The following derivation of the equivalent condition includes the case outside the scope of M.2. The second reflection requires the further steps in §§3–5. On $C\times T$ use $X=C,Y^*=T^*$ and put $b=F_3-G_3,c=F_3+G_3$. At weights 2, 4 and 6, for odd $i,j$ in the actual rectangle we have $W_{ij}(C,T^*)=0$. Indeed, on iterating the formula in §1, the only possible remainder is a multiple of $W_{i,g+1}(C,T^*)$ of weight at most 0, 2 and 4, respectively. Weight 0 vanishes. Once $F_2=G_2$ is established, every weight-two term with odd exponents vanishes. At weight 4 with both exponents odd there is no contribution from weight 3 because the coordinate series are centred. Hence $F_4=G_4$ and all the required remainders vanish. At weight 3 for $i=g-2,j=g-1$ the remainder has weight 1, so $V_3=-uc$, while $U_3=ub$.

At weight 6, taking $i=g-5,g-3$ gives the following equations, respectively. For $g=4$ we use only the second equation, omitting the term in $A(g-3,6)$ because $F_6=G_6=0$ by degree.
\[A(g-5,6)(F_6-G_6)+u A(g-5,3)bc=0,\qquad
 A(g-3,6)(F_6-G_6)-u A(g,3)bc=0 .\]
Indeed, the mixed term $F_3G_3$ has even exponents. The other contributions from earlier weights are
$ubc(A(i,3)-A(i+3,3)-uB_{i+3})$.
For $i=g-5$ we use $A(g-2,3)=-uB_{g-2}$, and for $i=g-3$ we use $A(g-3,3)=uB_g$.

When $g=4$ we have $A(4,3)=-3\ne0$, so the second equation alone gives $bc=0$. For $g\ge6$, the recurrence and symmetry at $r=6$, followed by the ratio above at $r=3$ and antisymmetry, give
\[\frac{A(g-5,6)}{A(g-3,6)}=\frac{18-(g-3)(g-2)}{(g-1)(g-2)},\qquad
 \frac{A(g-5,3)}{A(g,3)}=\frac{(g-4)(g+6)}{(g+2)^2}.\]
The denominator on the left in the first identity is the central coefficient. If it vanished, symmetry and the recurrence would force all coefficients to vanish. The second denominator equals $-uB_g\ne0$. The sum of the right-hand sides is $144g/((g-1)(g-2)(g+2)^2)>0$. Hence $bc=0$. After transposition if necessary, $b=0$, so the induction gives $C=-C$ and $F=G$.

\subsection*{3. Reduction to one full grid}

After interchanging the axes if necessary, we have $F=G$ and the reflection $x\mapsto-x$. This reflection also preserves coverage of the other grid, since it exchanges the two label families. We may replace $H,C$ by their unions with their reflections. For a grid of dimensions $a,b$ the number of hits required on the perimeter satisfies $2a+2b-4\le4g$, since each of the $2g$ lines contributes at most two. In particular, $C\cup(-C)$ cannot contain zero. Otherwise at $x=0$ all $g+1$ or more elements of $T$ would be roots of a single polynomial $F$. Thus $C\cup(-C)$ has even cardinality. The lower bound $g-1$ and the perimeter bound $g+1$ give cardinality exactly $g$.

If $H$ was full we chose the orientation with the full long class $H$, whose reflection follows from §2. If both long classes were shortened, then $|R|=g$. When $0\in H$, the roots of $F$ are precisely the elements of $R$. The weight-three equation for $R$ after transposition therefore gives $F_3=-2uF_3$, whence $F_3=0$. When $0\notin H$, parity of the cardinality and the perimeter bound give $|H\cup(-H)|=g+2$.

When both long classes were full we immediately have both reflections. Otherwise, after the above operations and apart from the case involving zero already settled, the following grids are covered.
\[K\times R,\quad C\times T,\qquad |K|=g+2,\quad |R|=|C|=g,\quad |T|=g+1,\quad K=-K,\quad C=-C.\]
Here $K=H\cup(-H)$ and we write $C$ for the enlarged short set. The axis $R$ is indeed full because $T$ is shortened. To obtain the second reflection it suffices to show that $F_3=0$. We can then apply §2 after transposition to $R\times H$.

\subsection*{4. Comparing the two systems of equations}

Suppose $F_3\ne0$. The first variable $x$ now describes the former second axis, with classes $R,T$, while the second variable $y$ describes $K,C$. Take
\[P(x,y)=F(x-y)F(x+y),\qquad W_{ij}=W_{ij}(R,K).\]
The matrix $W$ vanishes for $0\le i<g,0\le j<g+2$. It also vanishes for odd $j$ and for $i+j>2g$. At weights 0 and 1 its entries are $B_i$ and zero, respectively. At weight 3 for odd $i$ write
\[W_{i,2g-3-i}=w_i=2F_3(u B_{i+3}-A(i,3)).\]
Here $h_3(R)=2uF_3$ by the transposed equation in §2. For $s=(i+3-g)/2$ and $i+3\le2g$ we obtain directly
\[w_i=\frac{4F_3}{g(g-1)(g-2)} B_{i+3} f(s),\qquad f(s)=s(s-1)(2s+3h-1).\]
In particular, $w_{g+1}\ne0$.

Let $\delta=\sum T-\sum R$. Introduce two formal power series
\[D(z)=(1-\delta z)\frac{H_T(z)}{H_R(z)}=\sum d_a z^a,\qquad
 N(z)=\frac{H_C(z)}{H_K(z)}=\sum n_b z^b.\]
We have $d_0=n_0=1$, $d_1=0$ and $n_b=0$ for odd $b$. From each equation for $T\times C$ subtract the equation with its first index increased by one, multiplied by $\delta$. For $0\le i\le g-1$, $0\le j\le g-2$ this gives
\[0=\sum_{a,b\ge0} d_a n_b W_{i+a,j+b}. \tag{1}\]
The sum is finite for each $(i,j)$. The terms with $(a,b)=(0,0),(0,2)$ always vanish since the corresponding entries lie in the rectangle on which $W$ vanishes.

\subsection*{5. Induction and divisibility}

For successive even $t=2r\ge2$ we prove $d_t=d_{t+1}=0$ and, for $t\ge4$, also $n_t=0$. At the start of the step we have $d_1=\ldots=d_{t-1}=0$ and $n_b=0$ for $3\le b<t$.

\textbf{Size condition.} The first equality implies
\[\sum_{x\in T} x^a=\sum_{x\in R}x^a+\delta^a\qquad(0\le a<t).\]
For $a>0$ this follows from the formal logarithm of $D$ at zero. The equality for $a=0$ follows from the cardinalities. Translate all elements and $\delta$ by the same amount back to the original integer indices. The binomial theorem preserves the equalities. In these coordinates $\delta$ has the parity of the elements of $T$. The Laurent polynomial
$\sum_{x\in T}z^x-\sum_{x\in R}z^x-z^\delta$
has a zero of multiplicity at least $t$ at unity, since the sums of falling factorials also agree. After shifting the exponents to remove negative powers, we can divide in $\mathbb Z[z]$ by $(z-1)^t$. The value at $-1$ has absolute value $2g$ because $R,T$ have opposite parities. Hence
\[2^{t-1}\mid g,\qquad h\ge 2^{2r-2}.\]
In particular, $t+1\le g$ for $g\ge4$. All indices below are therefore admissible.

\textbf{Inductive step.} For $t=2$ put $q=0$ in the equations of this step, and for $t\ge4$ put $q=n_t$. Taking $(i,j)=(g+2-t,g-2)$ for $t\ge4$ gives
\[d_tB_{g+2}+qB_{g+2-t}=0. \tag{2}\]
For $t=2$ we do not use this equality. At $(i,j)=(g+1-t,g-2)$, weight $t+1$ gives $d_{t+1}B_{g+2}=0$ because weight 1 vanishes and $n_{t+1}=0$. Hence $d_{t+1}=0$.

At weight $t+3$ take successively $(i,j)=(g-1-t,g-2),(g+1-t,g-4)$. In (1) only terms with $a+b=t,t+3$ can remain. Weight 1 vanishes and the terms with $a+b=t+1$ have already vanished. Products involving both $n_2$ and $d_{t+1}$ vanish, and for $t=2$ the term involving $n_2$ alone lies in the rectangle of vanishing entries. Since $w_{g-1}=0$, we obtain
\[d_{t+3}B_{g+2}+q w_{g-1-t}=0,\qquad
 d_{t+3}B_{g+4}+d_t w_{g+1}+q w_{g+1-t}=0. \tag{3}\]
For $t=2$ these equations give $d_5=d_2=0$. For $t\ge4$, after eliminating $d_t,d_{t+3}$ by (2) and (3), the coefficient of $q$ multiplied by $B_{g+2}$ is
\[B_{g+2} w_{g+1-t}-B_{g+4}w_{g-1-t}-B_{g+2-t}w_{g+1}.\]
Dividing by $B_{g+2-t} w_{g+1}\ne0$ gives
\[\frac{(h+2)(h+r-1)}{(h-1)(h+2-r)}\frac{f(2-r)}{f(2)}
 -\frac{f(1-r)}{f(2)}-1. \tag{4}\]
Let $r\ge2$. Divisibility gives $h\ge4^{r-1}\ge r^2$. Put
\[D_*=(h-1)(h+2-r)\big(f(1-r)+f(2)\big)-(h+2)(h+r-1)f(2-r).\]
Collecting powers of $h$ gives
\[\begin{aligned}
D_*/r={}&6h^2(h-r^2+r+1)\\
&+(r-2)\big[h(4r^2-7r+9)+(r-3)(2r-5)\big].
\end{aligned}\]
The first term is positive. The second vanishes for $r=2$ and is positive for $r\ge3$ because $4r^2-7r+9=r(4r-7)+9>0$. Expression (4) equals $-D_*/((h-1)(h+2-r)f(2))$. The denominator is positive, so (4) is negative.

Thus $q=d_t=0$, completing the inductive step. This would require the fixed positive integer $g$ to be divisible by arbitrarily high powers of two, a contradiction. We obtain \textbf{$F_3=0$} and hence the second reflection.

\subsection*{6. Scope of the conclusion}

Having obtained both reflections, we have $F=G$ and $F(z)=F(-z)$. The perimeter of any actual grid of dimensions at least $g,g+1$ or $g-1,g+2$ requires at least $2g-1$ distinct lines. There is always at least one such grid. Repetition of a common label would cost two lines. All labels are therefore distinct, and zero cannot be a label because the cardinality $g$ is even. By the induction in §2 all full classes are symmetric, including the full short classes after the appropriate transposition. Each axis has a full class of a single parity, so its centre is integral. Reflection cannot enlarge a shortened class beyond its full size, because coverage is preserved under the extension and Lemma 6 of Davies applies. A set closed under reflection has odd cardinality exactly when it contains zero. Hence closure preserves the original size of a shortened class containing zero and otherwise adds one index.

The geometry of a shortened class containing zero remains a separate issue. For a short class, the other class in its grid has at least $g+1$ elements, ruling out zero. For a long class, every element of the accompanying short class belongs to $L$. If the short class is full, it equals $L$. The theorem alone does not exclude this case.

\subsection*{7. Checks of the formulae}

The accompanying checks verify the weight-six calculation by direct expansion of the product and series for four sets of coefficients for each even $g=4,6,\ldots,80$. They verify the required matrix ranks in §2 over the same range. They also check the ratio identities and the sign of (4) at admissible steps up to $g=256$. The calculations use exact rational arithmetic and a fixed seed. All these checks passed. The general proof is independent of their range.

\section{Exclusion of imbalance for \texorpdfstring{$h\ge10$}{h >= 10}}

We use Davies's method for rectangles and the argument in §§6–7 of the proof for boards of order 7 modulo 8. We count the two majority grids jointly and subtract the second moment of the missing labels.

\textbf{Conditional theorem.} Let $g=2h$, $n=8h+3$, $h\ge10$. For a colour split of $g$ and $g+2$, suppose the two minority grids are $K_x\times J_y$ and $J_x\times K_y$. On each axis the classes have opposite parities and sizes $g+2,g$, with at most one index omitted in total on that axis. Suppose also that, after translation to the minority means, the minority label families $D=y-x$, $S=y+x$ satisfy $D=S=-S$. Then domination is impossible. This covers the cases in which a coordinate is repeated on zero, one or two axes. The preceding reflection theorem establishes the two required reflections separately.

\subsection*{Closure and zero coordinates}

On an axis with an omission there are as many queens as occupied indices. An axis without an omission has exactly one excess occurrence. At least one grid has perimeter at least $4g-2$. Since a diagonal meets the perimeter at most twice, the common label set has $g$ distinct elements and takes the form $\pm L$, where $L$ has $h$ positive elements. In particular, zero is not a label.

Reflecting either axis independently preserves coverage. We take the closure of the coordinate sets under reflection, even beyond the board. Davies's bound $\lceil u/2\rceil+\lceil v/2\rceil\le g+1$ for a grid of size $u\times v$ permits the addition of at most one index to a shortened class and none to a full class. On each axis one class is full and symmetric. Its centre is integral since the extreme indices have the same parity. The closure of a shortened class has full size unless the class contains zero. In that case the class is already symmetric and has one fewer element. Each addition preserves the parity of the indices in its class.

Choose one grid $K\times J$ with the long class on the first axis, transposing if necessary. Let $P,Q$ denote the original parities of $K,J$. Let $a_K,a_J$ indicate a reduction of the respective class by one from its full size, and $\delta_K,\delta_J$ an excess occurrence of an occupied index of the corresponding parity. All four indicators are zero or one. Write $\lambda_I=a_I+\delta_I\le1$. If $w$ minority queens have coordinate parities $P,Q$, adding the numbers of queen coordinates of the two indicated parities gives
\[2w+(g+2)=(g-P+\lambda_K)+(g+2-Q+\lambda_J).\]
Hence $h-1\le w\le h+1$ and, by integrality, $w-\lambda_K\ge h-1$. The minority uses both parities on both axes.

The class $J$ cannot contain zero since that would require $K\subseteq\pm L$, although $|K|\ge g+1$. Let $A=\max K,\ B=\max J$ after closure. We have $A>B$, since otherwise each non-negative $x\in K$ would require $L$ to meet the pair $B\pm x$. The pairs are disjoint and there are $h+1$ of them. When $A>B$, each positive $y\in J$ requires one element of $L$ in the pair $A\pm y$. Thus
\[J=\pm\{A-p:p\in L\},\qquad A-B\le p\le A+B.\]
If $0\notin K$, each positive element of $K$ on the side at $B$ has the form $|B-p|$ or $B+p$, with the latter possible only for $p=A-B$. Counting forces $d=\min L=A-B$, and all values $|B-p|$ are positive, pairwise distinct and different from $A$. Hence $A+B\notin L$ and
\[K=\{\pm A\}\cup\pm\{B-p:p\in L\}.\]
If $0\in K$, then $J=\pm L$, so $\max L=B$, $L=A-L$ and $d=\min L=A-B$. The description of $K$ remains valid because one of the $h$ values $|B-p|$ is zero and we still need $A$.

For $p\in L$ consider the point $(d-B,p-A)$. Its absolute labels are $|p-2d|$ and $|p-2B|$. The second lies outside $L$ except when $p=B$ and zero belongs to $K$. Indeed, for $p\ge2B$ it is smaller than $d$, while for $p<2B$ the presence of $2B-p\ne p$ would repeat $|B-p|$. We therefore have the descent $p>d\Rightarrow p\ge3d,\ p-2d\in L$ apart from the stated exception. In the exceptional case $h\ge3$ guarantees an element between $d$ and $B$, so descent gives $3d\in L$ and hence $B-2d=A-3d\in L$. In all cases
\[L=\{d,3d,\ldots,(2h-1)d\}.\]
The minority coordinates are multiples of $d$ of absolute value at most $(2h-1)d$, so $d$ is odd. If $0\in K$, this class contains all even multiples in that range, namely $0,\pm2d,\ldots,\pm(2h-2)d$. Here an even multiple has an even multiplier. All these coordinates are genuinely empty, so the minority could use no even index on that axis. This excludes zero.

\subsection*{The step parameter and the radii}

Each actual class now consists of a full symmetric class with at most one sign of one radius removed. We have $d<5$ since $2h-1>\lceil n/5\rceil$ for $h\ge10$. If $d=3$, no long class can have a maximum divisible by three. Otherwise at least $2h+1$ of its indices and at least $2h-1$ indices occupied by the minority would belong to a single residue class. Before deletions each long class therefore has $h+1$ indices in each of the residue classes 1 and 2. Split $K_x\times K_y$ into the four grids defined by these residues. The perimeter of each requires at least $u+v-2$ lines. Summing gives at least $8h-4$ lines counted with multiplicity, since removing one index reduces the sum by two. In this count each difference or sum label occurs twice for residue 0 and once for either other residue. Thus the number $N_0$ of occurrences of majority labels divisible by three satisfies
\[4h-8\le N_0\le 2h+2+\lceil n/3\rceil+1-2h=\lceil n/3\rceil+3.\]
For the upper bound, only a queen with both coordinates divisible by three can contribute two occurrences. On either axis there are at most $\lceil n/3\rceil+1$ such coordinates, counting the repetition, of which the minority uses $2h$. This gives a contradiction starting at $h=10$.

It remains to consider $d=1$. For each grid $2B\notin L+L$, since otherwise $K$ would have a repeated radius or contain zero. Thus $B\ge2h$. The positive radii of $K$ are $A-2i$ for $0\le i\le h$, and those of $J$ are $A-1-2i$ for $0\le i<h$. The minority coordinates have absolute value at most $2h-1$. On the axis of $K$, at most $A-2h-1$ indices of its parity are available with absolute value below $A-2h$, with a further allowance of $\lambda_K$ for deletion or repetition. Hence $A\ge3h$.

\subsection*{The two majority grids}

From now on $A\ge B$ denote the maxima of the \textbf{two long} classes $K_x,K_y$, after transposition if necessary. The classes $J_x,J_y$ then have maxima $B-1,A-1$. Since $J_x,K_x$ have different parities, $\Delta=A-B$ is even. Let $a,b$ count the total deletions from the long and short classes, respectively, with $c=a+b\le2$. For a pair of signs $z=(\epsilon,\eta)$ consider the points
\[K:\quad (\epsilon(A-2i),\eta(B-2j)),\quad 0\le i,j\le h,\]
\[J:\quad (-\epsilon(B-1-2j),-\eta(A-1-2i)),\quad 0\le i,j<h.\]
Write $r=h+1$, $k=j-i$, $s=i+j$, $\alpha_k=\Delta+2k$, $\beta_s=A+B-2s$. For K the first and second labels, including their families, are given in the table.

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.15}\begin{tabular}{@{}ccc@{}}\toprule
$z$ & First $P(z,k)$ & Second $Q(z,s)$\\\midrule
$++$ & $D=-\alpha_k$ & $S=\beta_s$\\
$--$ & $D=\alpha_k$ & $S=-\beta_s$\\
$+-$ & $S=\alpha_k$ & $D=-\beta_s$\\
$-+$ & $S=-\alpha_k$ & $D=\beta_s$\\
\bottomrule\end{tabular}\par\smallskip\tbl{Labels for each pair of signs.}\end{minipage}\par

For J the labels are $P(z,k)$ and $Q(-z,s+1)$. For fixed $z,k$ the absence of the first label therefore forces $r-|k|$ second labels in K and $r-1-|k|$ in J before deletions. In each list consecutive indices of the second label differ by two. Each deletion affecting the specified signs costs at most one point of the list.

Count distinct first labels for $0\le k\le h$ and second labels for $0\le s\le2h$. Since $B\ge3h$ we have $\beta_{2h}\ge\alpha_h$. We count any common endpoint among the first labels, so it costs one forced occurrence in K only for $k=0$. Let $M$ count the missing first labels and $U$ the second labels present outside the overlap. In total the majority has $4h+4$ label occurrences. Hence $U-M$ plus the number of other labels present is at most 2 when $\Delta=0$ (one zero per family) and at most 0 when $\Delta>0$.

\subsection*{The case $\Delta=0$}

Group the first labels by family, associating each group with the second labels of the opposite family. Let $t,u$ denote this group's contributions to $M,U$. When $t>0$ let $k$ be the smallest non-negative index of a missing label and put $w=r-k$. Since $P(z,k)=P(-z,-k)$, both signs of the second label are forced. For each sign, K and J give opposite parities of the second label index. Each deletion removes at most one forced occurrence in the whole group, since for opposite sign pairs it affects only one of the two lists in a given grid. Thus
\[u\ge4w-2-c-2[k=0].\]
For $k>0$ we have $t\le2w$, so $u-t\ge2w-2-c\ge-2$. For $k=0$ we would have $t\le2h+1$ and $u-t\ge2h-1-c$, too large even allowing a loss of two in the other group. Both zeros are therefore present.

Summing $u-t\ge t-2-c$ gives $M\le6+2c$. We also have $2w-2-c\le4$, so $w\le4$. For $w=4$ equality must hold. Then $t=8$ and both signs are missing at all four largest indices. Their mean square is at least $(2h-4)^2$. For $w\le3$ each missing label has absolute value at least $2h-4$. The sum of squares of the missing labels is therefore at least $M(2h-4)^2$.

\subsection*{The case $\Delta>0$}

Split the lists by $z$ and by the parity $p$ of the first or second label index. Let $t_{zp},u_{zp}$ denote their contributions to $M,U$. Write $\ell_z$ for the number of deletions in K affecting signs $z$, so that $\sum_z\ell_z=2a\le4$. If the first missing label in a given list has index $k\ge0$, then with $w=r-k$ we have
\[t_{zp}\le\lceil w/2\rceil,\qquad u_{zp}\ge w-\ell_z-[k=0].\]
Across the two lists for a given $z$ the total loss, defined as the sum of the positive parts of $t_{zp}-u_{zp}$, is at most $\ell_z$. This is immediate for $\ell_z=0$. For $\ell_z=1$ a loss is possible only at $w=1$. For $\ell_z=2$ each loss is at most one, since for $w=1$ we have $t_{zp}\le1$, while for $w\ge2$ the preceding formula and $r\ge11$ suffice.

Pair the list $(z,p)$ with $(-z,1-p)$. Each pair of lists has at most $r$ missing first labels. If $P(z,k)$ is absent with $k\equiv p\bmod2$, even for a negative index, then K and J together force at least
\[2(r-|k|)-1-c-[k=0]\]
second labels in this pair. For $k=-1$ the first label lies outside both main lists. Its absence would give a surplus of at least $r-5>4$, which the remaining lists cannot offset. When $\Delta\ge4$ this forces four additional labels. In that case absence at $k=-2$ also gives a surplus of at least $r-7$, impossible given the four labels already required. The presence of all first labels for $k=-2$ adds at least two more, exceeding the total allowable loss of four. Hence $\Delta=2$ and both zeros are required at $k=-1$.

For $k=0$ an omission forces a surplus of at least $r-4>4$. If the smallest non-negative index of a missing label in a pair of lists is $k>0$, the pair has at most $w=r-k$ missing labels, one per index. Its surplus is at least $w-3$, and including both zeros and the other lists gives at least $w-3+2-4$. Thus $w\le5$ and the absolute values of missing first labels are at least $2h-6$.

The preceding bounds for individual lists yield $u_{zp}\ge2t_{zp}-\ell_z-[p\equiv h\bmod2]$, also for lists with no missing labels. Hence $U\ge2M-4-4a$. Since $U-M+2\le0$, we obtain $2\le M\le 2+4a\le10$.

\subsection*{The second moment}

Retain one occurrence of each first label present and both zeros, counting zero only once per family. This leaves $q=M+2$ unretained occurrences for $\Delta=0$ or $q=M-2$ for $\Delta=2$. Discard from the calculation every queen with at least one unretained occurrence. At least $v=4h+2-q-e$ distinct coordinates remain on each axis, where $e=0$ for $c=2$ and $e=1$ always suffices.

Put $F(x)=x^3-x$. For $v$ distinct integers the sum of squares relative to any origin is at least $F(v)/12$, by comparing the sum of squared pairwise distances with that for consecutive integers. Applying $D^2+S^2=2(x^2+y^2)$ gives
\[4F(v)\le8F(2h)+8F(2h+1+\Delta)-12M(2h-4-\Delta)^2.\]
The first term on the right accounts for two families of odd labels from $-(2h-1)$ to $2h-1$, and the second for two families of even labels from $-(2h+\Delta)$ to $2h+\Delta$. We used the sum of squares $F(l)/3$ for $l$ numbers centred at zero with common difference two.

For $\Delta=0,c<2$ we have $M\le6+2c\le8$. The smallest difference between the two sides is therefore attained at $M=8$, $q=10$ and $e=1$, retaining the subtraction of $96(2h-4)^2$. In the remaining cases the worst value is $M=10$, since increasing $M$ by one decreases the difference by $12(v(v-1)-(2h-4-\Delta)^2)>0$. The table gives the coefficients of the left-hand side minus the right-hand side in the basis $1,u,\binom u2,\binom u3$ for $u=h-10$, obtained by substitution.

\par\smallskip\noindent\begin{minipage}{\linewidth}\centering\small\renewcommand{\arraystretch}{1.15}\begin{tabular}{@{}cccc@{}}\toprule
Condition & $v$ & Subtracted on the right & Coefficients\\\midrule
$\Delta=0,c=2$ & $4h-10$ & $120(2h-4)^2$ & 840, 12960, 5376, 768\\
$\Delta=0,c<2$ & $4h-9$ & $96(2h-4)^2$ & 5856, 14448, 5568, 768\\
$\Delta=2$ & $4h-7$ & $120(2h-6)^2$ & 6144, 17232, 6144, 768\\
\bottomrule\end{tabular}\par\smallskip\tbl{Coefficients of the difference in the binomial basis.}\end{minipage}\par

Each row gives a contradiction from $h=10$ onwards. The range $2\le h\le9$ remains for separate verification. This proof assumes both reflections have been established. The descent when the long axis contains zero uses $h\ge3$.

\lead{small8}{Finite check for \texorpdfstring{$2\le h\le9$}{2 <= h <= 9}}
We use the reflections and the description of $K,J$ preceding the moment bound. For $h\ge3$ the descent gives the label progression even when $K$ contains zero. For $h=2$ we allow any two positive odd labels. If either long class omits zero, descent in that grid forces an odd step. If both contain zero, the short classes equal $\pm L$ and have parity opposite to that of the long classes on their respective axes.

Let $b=4h+1$. The mean queen coordinate lies on the board. At least one sign of every radius is an actual coordinate, so each radius is at most $2b$ and each absolute label at most $4b$. For every set $L$ and every admissible value of $A$ we reconstruct $K,J$ and check coverage. We combine the two grids, transposing the axes to order the pair. On each axis we consider two full classes or the deletion of one index. By reflection it suffices to delete a positive index. The presence of zero already shortens the long class by one.

After testing the availability of partners for the minority labels we form a bipartite graph. Each majority target at the intersection of empty lines gives an edge between its difference and sum. Every cover contains an inclusion-minimal vertex cover. We choose a vertex or all its neighbours with a limit of $g+2$ in either family. For each translation of the board and each admissible repetition of an occupied index we complete the two families with multiplicities.

For coordinate multisets $U,V$ and label multisets $D,S$ the necessary conditions are
\[
 \sum D=\sum V-\sum U,\quad \sum S=\sum V+\sum U,\quad
 \sum D^2+\sum S^2=2\left(\sum U^2+\sum V^2\right).
\]
Subtract the known contributions. Missing labels must be attainable on $U\times V$. In the first program no completion reaches reconstruction of a placement. The second program also admits nonminimal covers. It leaves two intermediate possibilities at $Q_{19}$, each with ten occupied lines on each axis. We tested all $10!=3\,628\,800$ bijections for each possibility. None satisfied the colour and coverage conditions.
\results{Axis pairs}{Covers I}{Covers II}{Survivors}{Two searches of the same geometries after reduction.}
This settles the final case of the theorem. The cover counts in the table refer to intermediate objects. The last column gives the number of candidates remaining after all tests in each implementation.

\clearpage\pdfbookmark[0]{References}{paperrefs}
\end{document}